\documentclass[12pt]{article}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage{needspace,microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={The consistency strength of Feferman's systems for the foundations of category theory},
  pdfauthor={Zhenyu Sun}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\allowdisplaybreaks[1]
\setlist{itemsep=2pt,parsep=0pt,topsep=5pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{question}[theorem]{Question}
\newcommand{\Z}{\mathsf{ZFC}}
\newcommand{\Zm}{\mathsf{ZFC}^{-}}
\newcommand{\pa}{\mathsf{PA}}
\newcommand{\Ss}{S^*}
\newcommand{\Sd}{S^{**}}
\newcommand{\FS}{\mathsf S}
\newcommand{\V}{\bar V}
\newcommand{\Pow}{\mathcal P}
\newcommand{\Ord}{\operatorname{Ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ex}{\operatorname{ext}}
\newcommand{\Con}{\operatorname{Con}}
\newcommand{\RP}{\mathsf{RP}}
\newcommand{\Rdef}{\RP_{\mathrm{def}}}
\newcommand{\mc}{\mathsf{Mac}}
\newcommand{\Base}{\mathsf B^{-}}
\newcommand{\CC}{\mathsf C}
\newcommand{\TT}{\mathsf T}
\newcommand{\KK}{\mathsf K}
\newcommand{\cw}{\mathrel{<_{\mathrm{Con}}}}
\newcommand{\ec}{\mathrel{\equiv_{\mathrm{Con}}}}
\newcommand{\DD}{\mathsf D}
\newcommand{\PP}{\mathsf P}
\newcommand{\ZZ}{\mathsf Z}
\newcommand{\sat}{\operatorname{Sat}}
\newcommand{\cf}{\operatorname{cf}}

\newcommand{\tc}{\operatorname{tc}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\doi}[1]{\textsc{doi}: \href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\secname}[1]{Section~\ref{#1}}
\numberwithin{equation}{section}

\title{The consistency strength of Feferman's systems\\
       for the foundations of category theory}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle

\begin{abstract}
In Feferman's $S^*$, a formula involving large objects selects a
subset of any small set. The additional scheme of $S^{**}$ represents
its trace on all small sets by one object. We prove
\[
                         S^{**}\vdash\Con(S^*).
\]
We exhibit a theory strictly between the two in consistency
strength, assuming consistency of $S^{**}$. It adds a cardinal
existence axiom to $\Zm$, taken with Collection. For each system we give an equiconsistent
theory of pure sets. These theories differ only in where they reflect
definable relations, at an inaccessible $\kappa$ or at $\kappa^+$.
Both ask for a $\Delta_2$-definable homogeneous sequence. Requiring
a set graph yields $\Con(S^{**})$. With the same local schemes,
strict prenex $\Pi_2$ rank reflection falls below both systems,
whereas closing the class under bounded quantification gives a
reflection scheme above both. We axiomatize the respective small-set consequences
over $\Z$.
\end{abstract}

\tableofcontents

\Needspace{6\baselineskip}
\section{Introduction}\label{sec:intro}

Suppose a property of small groups is expressed by a formula that
quantifies over arbitrary categories. Given a small family of groups,
one can ask for the subfamily having this property. One can also ask
for a single object whose members among the small groups are precisely
the groups having the property. In the second question one may choose the family
\emph{after} the object has been supplied.

Feferman's systems for the foundations of category theory
\cite{Fef} distinguish these two requests. In $\Ss$ a distinguished
universe $\V$ of small sets satisfies $\Z$. The surrounding universe
has stratified comprehension, as in Jensen's NFU \cite{Jen}.
Small Replacement applies to formulas of the whole language, so it
answers the first question even when the formula has no stratification.
The additional scheme of $\Sd$ answers the second. For every formula
$\varphi$ with parameters it gives an object $X$ such that
\begin{equation}\label{e:trace}
        \forall x\in\V\quad
        \bigl(x\in X\ \longleftrightarrow\ \varphi(x)\bigr).
\end{equation}
The scheme leaves membership in $X$ outside $\V$ unspecified.
How much consistency strength does this freedom to form a trace cost?

The precise formulation matters here. Ernst's diagonal argument
\cite{Ernst} applies to one reading of the joint requirements for
unrestricted categories discussed in \cite[\S2.1]{EGM}. For the two
formal systems at issue here, Enayat, Gorbow and McKenzie gave a
common upper bound of one strongly inaccessible cardinal over $\Z$
and a lower bound for $\Ss$ of Zermelo set theory with Choice and an
inaccessible cardinal \cite[Theorems 23, 24 and 26]{EGM}. Their
Questions~25 and~27 ask for the exact consistency strengths relative
to extensions of $\Z$. Throughout we use the axiom list and numbering
of their arXiv preprint.

\Needspace{6\baselineskip}
\subsection{The separation}

Write $A\cw B$ when $B$ proves the usual arithmetical sentence
$\Con(A)$. For each pair below, strictness means that Peano arithmetic
$\pa$ proves $\Con(B)\to\Con(A)$ and, provided $B$ is consistent,
does not prove the converse. We write $A\ec B$ when $\pa$ proves
the equivalence of the two consistency statements.

Let $\Zm$ denote set theory with the axioms of $\Z$ except Power Set,
using full Separation, \emph{Collection} and the well-ordering
principle. The choice of Collection matters for cardinal arithmetic
\cite{GHJ}. For $0\le j\le 2$, let $\KK_j$ be $\Zm$ together with
the existence of an uncountable regular limit cardinal $\kappa$ and
the initial sequence of infinite cardinals through
\[
                      \aleph_{\aleph_{\kappa^{+(j+1)}}}.
\]
The superscript $+m$ indicates $m$ successive cardinals. The successors
and both indexed enumerations are required to exist, with the latter
given by set functions. Write $I$ for the existence of a strongly
inaccessible cardinal.

\Needspace{5\baselineskip}
\begin{theorem}[Separation]\label{t:mainbounds}\label{k:chain}
The following comparisons hold, each strict if the theory on its
right is consistent.
\[
             \KK_0\cw \Ss\cw \KK_1\cw \Sd\cw \KK_2\cw \Z+I .
\]
In particular, $\Sd\vdash\Con(\Ss)$.
\end{theorem}

The change of index comes from a coding problem. In a universe
of well-founded graphs we obtain a copy
$U=V_\kappa$ of the small sets and a map $j$ satisfying
$j(x)=\{j(y):y\in x\}$. A moved set has a moved member. Repeating
this choice would give a descent in rank, say
$\alpha_0>\alpha_1>\cdots$. Foundation rules out a \emph{set} coding
this descent. The choice rule involves $j$, and the graph universe
supplies Collection only for formulas of pure membership.

Suppose a set injection $e$ in the graph universe codes the
ordinals in a bounded interval containing these ranks.
If the codes are elements of $U$, small Replacement can collect
$n\mapsto e(\alpha_n)$. If the codes are subsets of $U$, the
information we want consists of all the rows of
\[
                 \langle n,u\rangle\in C
                 \quad\longleftrightarrow\quad
                 u\in e(\alpha_n).
\]
Every position $\langle n,u\rangle$ is small. The trace
scheme~\eqref{e:trace} supplies the rows of $C$. In either case
one can now decode the ranks by pure Separation with $e$ as a
parameter, contradicting Foundation. These two arguments exclude
moved sets of rank below $\kappa^+$ and $(2^\kappa)^+$, respectively.
In the reverse construction the same distinction determines how
many names a model of indiscernibles must carry.
Section~\ref{sec:bounds} derives the two cardinal enumerations
from these estimates and proves Theorem~\ref{t:mainbounds}.

\Needspace{6\baselineskip}
\subsection{An exact comparison in the membership language}

Put $\FS_0=\Ss$, $\FS_1=\Sd$, $\theta_0=\kappa$ and
$\theta_1=\kappa^+$. Our common background $\Base$ is Mac Lane set
theory with a rank hierarchy and a designated uncountable regular
strong limit cardinal $\kappa$. The precise axioms are given in
Section~\ref{sec:base}. They allow a set to carry a well-order
for which no isomorphic ordinal exists.

The scheme $\Rdef(\theta)$ asks for arbitrarily long proper initial
segments of $\theta$ that reflect a given finite list of formulas
in the order expanded by finitely many definable relations. It also
requires the restrictions of the relations to be sets. All parameters
are allowed. At $\kappa$ this recovers small Replacement for ambient
formulas. At $\kappa^+$ the initial segment can contain all the codes
of small sets, so the same scheme recovers traces on $U$.

The second principle is a partition sentence $\DD_\mu$, for $\mu=2$
or $\kappa$. Some initial ordinal $q>\kappa$ must work for every set
coloring $[q]^{<\omega}\to\mu$. The required increasing sequence of
length $\omega$ is homogeneous separately at each arity. One
$\Delta_2$ definition with parameters must give all its entries, and
the definition may depend on the coloring. The graph need not be a
set. Definition~\ref{d:partition} specifies the coding. Put
\[
           \PP_i(\mu)=\Base+\Rdef(\theta_i)+\DD_\mu .
\]

\Needspace{5\baselineskip}
\begin{theorem}[Interpretations]\label{t:main}
For $i=0,1$,
\[
               \FS_i\ec\PP_i(2)\ec\PP_i(\kappa).
\]
For every sentence $\sigma$ of pure membership,
\[
       \FS_i\vdash\sigma^{\V}
            \quad\Longleftrightarrow\quad
       \PP_i(\kappa)\vdash\sigma^{V_\kappa}
            \quad\Longleftrightarrow\quad
       \CC_i\vdash\sigma^{V_\kappa},
\]
where $\CC_i$ replaces $\DD_\kappa$ by the ordinal sum condition
\eqref{e:A} of Section~\ref{sec:base}.
\end{theorem}

Why allow a definition of a sequence in place of its graph?
In Section~\ref{sec:graph} a moved ordinal supplies a descent through
strong limit cardinals beyond the reach of the coding argument above.
An initial segment of the hierarchy records each step by the success
of one ordinal sum and the failure of another. In
Section~\ref{sec:partition} these decreasing cardinals bound the
ranks of finite homogeneous tuples. A strict drop of the truncated
ranks lets us extend one tuple at a time. The shift on terms in
Section~\ref{sec:reverse} needs only the resulting finite pieces.
The availability of a whole set of types in Section~\ref{sec:set}
will let us verify a model's axioms in one sentence.

There are two useful tests of this distinction. Requiring a set
as the answer to the binary partition problem suffices to prove
$\Con(\Sd)$. For rank reflection, even the position of bounded
quantifiers matters. With both local schemes present, strict prenex
$\Pi_2$ reflection has a set model provably in $\KK_0$. Allowing
bounded quantifiers outside the unbounded blocks in the usual
L\'evy class suffices, with either local scheme, to prove $\Con(\Sd)$.
Sections~\ref{sec:cut} and~\ref{sec:limits} identify a particular
trace that accounts for this change.

Finally, Section~\ref{sec:diagrams} gives recursive extensions
$\ZZ_i$ of $\Z$ with precisely the small-set consequences of
$\FS_i$. The axioms ask for models of finite fragments of
$\PP_i(\kappa)$ realizing prescribed finite diagrams. This answers
the comparison question for explicit extensions of $\Z$ while
retaining the dependence on those fragments.

\Needspace{6\baselineskip}
\section{Small domains and local reflection}\label{sec:base}

We give the axioms on each side of the comparison. The link between
them is a pair of closure properties of $U=V_\kappa$. These will
let us check the reflection schemes without constructing a new
reflecting segment for each interpretation.

\Needspace{6\baselineskip}
\subsection{The stratified systems}

In the presentation of \cite[\S5.2]{EGM}, capital letters range over
all objects and lower-case letters over the small ones. The language
has a constant $\V$ and a binary function $P$. Any two terms may occur
in a membership or equality atom. A \emph{stratification} assigns an
integer to each term occurrence. All occurrences of a given large
variable have one type, and a term has the type of each large variable
in it. In $s=t$ the types agree, and in $s\in t$ the type of $t$ is
one higher than that of $s$. Occurrences of small variables and of
$\V$ can be typed independently. Adding a common integer makes all types
nonnegative, as in \cite[Definition~5]{EGM}.

For example, $X\in X$ cannot be stratified. In contrast,
$\exists x\,(X=x\land Y=\{x\})$ admits a stratification with $X,Y$
at the same type. One assigns the second occurrence of $x$ one type
below the first. This permits a graph for the singleton map on the
small domain, a fact used in Section~\ref{sec:graph}.

Here are the axioms of $\Ss$, grouped by their use. Schemes allow
parameters of either sort and are universally closed.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For stratified $\varphi(X,\vec Z)$ and a fresh variable $Y$,
\[
    \exists Y\,\forall X\,
         (X\in Y\longleftrightarrow\varphi(X,\vec Z)).
\]
Nonempty objects with the same members are equal. The pairing
operation $P$ is injective on ordered pairs of objects.
\item Each small object is an object of the large sort,
$X\in\V\leftrightarrow\exists x\,(X=x)$, and every member of a small
object is small. There is a unique empty small object $\varnothing$.
In outer set operations we count as sets the nonempty objects and
this designated empty object \cite[\S5.1]{EGM}. In particular, power
sets contain only subsets that are sets in this sense.
\item For small $x,y$, the pair set $\{x,y\}$, union $\bigcup x$
and power set $\Pow(x)$ are small, and $P(x,y)=\{\{x\},\{x,y\}\}$.
Some small set contains $\varnothing$ and is closed under
$x\mapsto x\cup\{x\}$.
\item Every partial function from small objects to small objects
defined by a formula of the full language has a small image on each
small set. Every nonempty collection of small objects defined in the
same language has a membership-minimal member.
\item There is an object $C$ such that $P(X,Y)\in C$ determines at
most one $Y$ for each $X$ and
\[
    \forall X\,\bigl(\exists Z\,(Z\in X)
       \ \longrightarrow\ \exists Y\,(Y\in X\land P(X,\{Y\})\in C)\bigr).
\]
\end{enumerate}
The singleton in Universal Choice makes the two entries of $P$
compatible in type. On a small family of nonempty sets, (iv) collects
the pairs of inputs and chosen members, giving small Choice. Applying
(iv) to partial identities gives small Separation. Thus $\V$ satisfies
$\Z$. The system $\Sd$ adds the universal closure of
$\exists X\,\forall x\,(x\in X\leftrightarrow\varphi(x,\vec Z))$
for each formula of the full language, as in \eqref{e:trace}.

\Needspace{6\baselineskip}
\subsection{The membership language}

Our comparison theories use membership and a constant $\kappa$.
We take $\mc$ to consist of Extensionality, Empty Set, Pairing, Union,
Power Set, Infinity, set Foundation, bounded Separation, transitive
containment and the well-orderability of every set. See \cite{Mat}
for Mac Lane set theory. Set Foundation gives a minimal member of
each nonempty set. Transitive containment puts each set inside a
transitive set. A bounded quantifier ranges over the members of a set.

In $\Base$ we add the existence, for each ordinal $\alpha$, of the
function giving the hierarchy through $V_\alpha$ by the empty set,
power set and limit union clauses. Every set must belong to some level.
We also require $\kappa$ to be an uncountable regular strong limit
initial ordinal. Regularity excludes cofinal set maps from smaller
ordinals. For an infinite initial ordinal $\rho$, write $\SL(\rho)$
for the strong limit condition
\[
     \forall\xi<\rho\ \exists\eta<\rho\
                    \bigl(\Pow(\xi)\text{ injects into }\eta\bigr).
\]
We include infinite initiality in $\SL$. In a theory without
Power Set the displayed condition includes the existence of the
set of all subsets of each $\xi<\rho$. Existence
of any successor cardinal used as a reflection point is part of
the corresponding theory.

Fix a finite list of relations $P_j$ on $\theta$ of arities $r_j$,
each defined by a membership formula with arbitrary set parameters.
Fix also a finite list $\Phi$ of formulas in the language of order
with the indicated predicates. For each such choice,
$\Rdef(\theta)$ requires that for every $\zeta<\theta$ there be
$\zeta<\beta<\theta$ and sets $p_j$ such that
\begin{equation*}\label{e:rp}
     p_j=P_j\cap\beta^{r_j},\qquad
     (\beta,<,\vec p)\prec_\Phi(\theta,<,\vec P).
     \tag{RP}
\end{equation*}
Agreement is required on every tuple from $\beta$ of the appropriate
length. On the right we substitute the definitions for the predicates
and restrict the order quantifiers to $\theta$. Thus each standard
choice of the two lists gives one first-order axiom.

A second feature of this language will let us describe the ordinal
cut. Write $\alpha+\gamma\downarrow$ if the concatenation of the
two well-orders is isomorphic to an ordinal, and
$\alpha+\gamma\uparrow$ otherwise. Longer sums refer to the full
concatenation. The set carrying the order always exists. The question
is whether its order type exists as an ordinal. Consider
\begin{equation*}\label{e:A}
 \forall\alpha\in\Ord\ \exists\gamma>\kappa\
 \bigl[\SL(\gamma)\land\alpha+\gamma\downarrow
                     \land\alpha+\gamma+\gamma\uparrow\bigr].
 \tag{A}
\end{equation*}
Set $\CC_i=\Base+\Rdef(\theta_i)+\eqref{e:A}$. In $\Z$ the recursion
assigning an ordinal to each predecessor segment would rule out
\eqref{e:A}. In our weaker theory the place where this recursion
fails will specify the next cardinal in a sequence.

\Needspace{6\baselineskip}
\subsection{Bounded constructions}

\Needspace{5\baselineskip}
\begin{lemma}\label{l:bounded}
In $\Base$ two set well-orders can be compared by initial segments.
Each infinite initial ordinal $\rho$ satisfies $|\rho\times\rho|=\rho$.
For $U=V_\kappa$,
\[
           |V_\alpha|<\kappa\quad(\alpha<\kappa),
                  \qquad |U|=\kappa .
\]
\end{lemma}

\begin{proof}
Suppose the inputs of a recursion form a well-order on $D$, the
values lie in $B$, and the test for a legal next value is bounded
after fixing the available tables as parameters. Assume uniqueness
at each step. Separate the graphs on initial segments obeying the
rule from $\Pow(D\times B)$. Two such graphs agree on their common
domain by considering a first disagreement. Their union therefore
gives a graph, which can stop short of $D$ only at a step with no
legal continuation. Well-order tests may use the power set of the
field as an explicit bound. In particular the union of all
isomorphisms of initial segments compares any two well-orders, since
one can match the next elements if both remain.

For multiplication, suppose there is a counterexample and choose
the least one $\rho$ up to a given counterexample. Injection tests
are bounded by power sets of products of the given bound. Order the
pairs by their maximum coordinate, breaking ties lexicographically.
An infinite initial ordinal is a limit, since shifting the natural
numbers by one absorbs a new point. Thus every proper initial
segment is contained in the square of a smaller
ordinal and has size less than $\rho$ by minimality. Here one finds
the cardinal of an ordinal by searching up to that ordinal. Assign
the least unused member of $\rho$ to each pair. No proper segment
exhausts $\rho$, so bounded recursion gives an injection.
Cantor--Bernstein applies in this theory. In its usual proof,
closure under the composite of two injections is obtained by
intersecting the closed supersets in the power set of the domain.

For the hierarchy, keep the function through $\kappa$ and
$\Pow(U\times\kappa)$ as parameters. The latter space bounds the
search for injections of each earlier level into an ordinal below
$\kappa$. At a successor, transport subsets along an injection and
use the strong limit condition. At a limit $\delta<\kappa$, for
each $\alpha<\delta$ take the least target ordinal and then the
first witnessing injection in a fixed well-order of the space of
graphs. Bounded Separation gives the table of these choices.
Regularity bounds the targets by one ordinal below $\kappa$, and the
multiplication just proved bounds the size of the tagged union.
All failure tests are bounded in the same parameters, so the
least-counterexample argument applies. At $\kappa$ itself the union
has size at most $\kappa$, and $\kappa\subseteq U$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{What the reflection point controls}

\Needspace{5\baselineskip}
\begin{lemma}[Local closure]\label{l:local}
Over $\Base$, assuming the reflection point exists,
$\Rdef(\theta_i)$ is equivalent to the corresponding condition below.
Definitions may use arbitrary parameters.
\begin{description}[leftmargin=3.7em,labelwidth=3.1em]
\item[\textup{(L0)}] Every definable partial function
$a\rightharpoonup U$ with $a\in U$ has its graph in $U$.
\item[\textup{(L1)}] Every definable subclass of $U$ is a set.
\end{description}
Condition \textup{(L1)} implies \textup{(L0)}. Either condition
gives induction on $\omega$ for arbitrary formulas and makes $U$
a model of $\Z$ scheme by scheme.
\end{lemma}

\begin{proof}
Fix a bijection $e:U\to\kappa$ by Lemma~\ref{l:bounded}.
For (L0), transfer the graph predicate to $\kappa$ by $e$.
The input codes are bounded in $\kappa$ by regularity. Reflect the
predicate and the assertion of existence of an output to a segment
longer than this bound. Every output then lies in the segment by
uniqueness. Pulling the restricted graph back gives a set.
Its range has size less than $\kappa$, so the ranks in the range
are bounded in $\kappa$ by regularity, using the hierarchy to read
them. This puts the graph in $U$.

For (L1), code the desired predicate on $\kappa$ and declare it
false on $[\kappa,\kappa^+)$. A reflecting segment longer than $\kappa$
already supplies the full trace. Given (L1), the graph
in (L0) is a definable subclass of $U$ since $U$ is closed under
pairing. The same rank estimate puts the graph in $U$. Partial
identities now give full Separation on small sets, in particular on
$\omega$, and hence the stated induction. Replacement in $U$ follows
from (L0). Rank closure and well-orderability give the other axioms
of $\Z$ there.

To prove the reverse implications, set $\theta=\theta_i$. The point
is to obtain a set graph with bounded range for every definable
partial map
\begin{equation}\label{e:locmap}
                     \eta^m\rightharpoonup\theta
                        \qquad(\eta<\theta,\ m<\omega).
\end{equation}
At $\kappa$ we have (L0) and regularity. At $\kappa^+$, choose for
each $\xi<\kappa^+$ a well-order on a subset of $\kappa$ of type
$\xi$, recording both field and relation. The space of codes can be
well-ordered, and the first choices form a set by bounding
isomorphisms in $\Pow(\kappa\times\kappa^+)$. Inject the inputs
into $\kappa$. In the row for each input record the field and
relation of its output code and a bit for definedness. This last
bit distinguishes an undefined value from the ordinal zero.
Each position, with its finite tags, belongs to $U$. By (L1)
the array is a set. Matching its rows with the table of codes recovers
the graph by bounded Separation.

Its range is bounded. Indeed a cofinal family of at most $\kappa$
ordinals below $\kappa^+$ would give an injection
$\kappa^+\to\kappa\times\kappa$ by assigning each ordinal the first
segment containing it and its code in that segment. The segment
injections can all be chosen in $\Pow(\kappa^+\times\kappa)$.
This also proves regularity of $\kappa^+$.

Apply \eqref{e:locmap} to characteristic functions to obtain the set
restrictions of predicates. A nonempty definable witness class in
$\theta$ now has a least member, since we can restrict it through
any one witness. Here and below, before closing a list $\Phi$
under subformulas, rewrite its formulas using Boolean connectives
and existential quantifiers. Thus failure of a universal statement
also calls for a witness. For each existential
subformula use its partial function of least witnesses.
Start above $\zeta$ and repeatedly take the least bound strictly
above the previous bound and every selected witness on tuples below
it. Equation~\eqref{e:locmap} justifies each step. Full induction on
$\omega$ gives the finite histories. Another application of
\eqref{e:locmap}, this time on $\omega$, collects the sequence of
bounds. Its supremum $\beta<\theta$ is closed under all the chosen
witnesses, since a finite tuple below the supremum occurs below one
of the bounds. Induction over the subformulas proves agreement
in~\eqref{e:rp}.
\end{proof}

\Needspace{6\baselineskip}
\section{From stratified comprehension to a cut in the ordinals}\label{sec:graph}

The obstacle to interpreting \eqref{e:A} is already visible at
$\alpha=0$. We need a strong limit cardinal $\gamma$ for which two
successive copies of $\gamma$ have no ordinal sum. The usual
interpretation by well-founded graphs gives us a universe $M$ in
which \emph{every} such sum exists. It also gives us a way to choose
where to cut off this universe.

Indeed, replacing the vertices of a graph by their singletons
induces a map $j$ on $M$. This map fixes the copy of each small set
and moves the largest cardinal of $M$. From a moved ordinal we shall
produce successively smaller strong limit cardinals. Their finite
sums will be cofinal in the cut.

\Needspace{6\baselineskip}
\subsection{Which families of graphs represent sets?}

Work in $\FS_i$. We call a set in the sense of stratified
comprehension an \emph{outer set}, using the designated empty set
when the defining condition has no instances. Write $D_*$ for the
universal outer set. In discussing graphs we use lower-case letters
also for vertices and graph codes, without any restriction of
smallness. Outer relations are coded with $P$.

First fix an outer well-order of $D_*$. To see how Universal Choice
gives one, consider well-orders on subsets of $D_*$ in which each
point $t$ is chosen from the complement $R_t$ in $D_*$ of its strict
predecessor segment. The choice test is $P(R_t,\{t\})\in C$. It is
stratified since $R_t$ and $\{t\}$ have the same type. Comparison by
initial segments and uniqueness of choice show that any two such
orders agree up to the exhaustion of one of them. Here comparison
uses just the union of the isomorphisms between initial segments,
a stratified construction. Taking the union of all the orders,
including their fields, gives a well-order. In fact, given a point
in a nonempty subset, it suffices to find the least point of that
subset up to and including the given one in any order containing it.
If any points remained outside the union, the chosen one could be
appended.

For outer cardinalities put
\[
  \iota(t)=\{t\},\qquad T|X|=|\iota''X|,\qquad
  \Delta=T^2|D_*|.
\]
The passage from a graph of pairs to the graph of pairs of
singletons is stratified in both directions. Thus $T$ preserves and reflects
cardinal comparison. This argument requires no outer graph for the
map $t\mapsto\{t\}$ on $D_*$.

Use Hinnion's interpretation~\cite{Hin,McK}. Code a graph by $P(F,R)$,
where $F$ is its field and $R$ its edge relation. Its cone at $t$
is the induced graph on the least predecessor-closed subset
containing $t$. Require the graph to be well-founded and extensional
and to be the cone at a vertex called its top. Well-foundedness here
is tested on outer sets. Including $F$ allows a single isolated
vertex, which will represent the empty set.

Let $\mathcal B$ be the outer set of isomorphism classes of these
graphs. Write $a\,E\,b$ if $a$ is the class of the cone at an
immediate predecessor of the top in a representative of $b$, and put
$\ex(b)=\{a:a\,E\,b\}$. The relation $E$ is well-founded and
extensional. The second fact we need is the following criterion for
an outer set
$X\subseteq\mathcal B$~\cite[Theorems 5.3, 5.4 and 5.6]{McK}.
\begin{equation}\label{g:size}
   \exists b\in\mathcal B\ \bigl(\ex(b)=X\bigr)
       \quad\Longleftrightarrow\quad |X|\le\Delta .
\end{equation}
We give the details that account for the two applications of $T$.

With vertices at type zero, a graph code has type one and its
isomorphism class type two. In a single graph, different vertices
give different cone classes. Otherwise choose a minimal vertex
whose cone is isomorphic to that of a different vertex. Such an
isomorphism must fix each immediate predecessor by minimality, and
extensionality then identifies the vertices. It follows that the
class of the cone at $t$ can be paired with $\{\{t\}\}$ by a
stratified formula. This bounds the number of \emph{all} cones in
one graph by $\Delta$.

To check well-foundedness of $E$, choose a representative of a
class in a nonempty outer subset of $\mathcal B$. Take a minimal
vertex whose cone class belongs to that subset. For extensionality,
suppose two tops have the same predecessor classes. Match the
corresponding cones by isomorphisms. The matches agree on overlaps
since the image of a vertex is determined by its cone class.
Their union, extended to the tops, gives an isomorphism. Here a
top never occurs in a cone strictly below it. Indeed, among vertices
whose cones contain a given $t$, a minimal one must be $t$ itself,
since a cone consists of its vertex and the cones of its predecessors.
Thus no predecessor of $t$ has $t$ in its cone.

For the converse of \eqref{g:size}, label the $a\in X$ by distinct
double singletons $\{\{t_a\}\}$. In the first representative of $a$
in our outer well-order replace each vertex $v$ by $P(0,P(t_a,v))$.
Here $0,1$ are distinct small tags. This forms disjoint components
with $t_a$ and $v$ at the same type and leaves $P(1,0)$ free.

We describe the collapse of \cite[Lemma~5.5]{McK} for this coding.
In the union of the components identify vertices with isomorphic
cones. Represent each class by its least vertex in the outer
well-order. This keeps the type of a vertex unchanged. For the
two uses of the well-order, on graphs and on vertices, use
separate parameter variables and instantiate both by the same order.
Cone isomorphism is a stratified test, so the representative map
and the relation induced on representatives are outer sets.

Equivalent vertices have the same predecessor classes. Conversely,
agreement of predecessor classes gives a cone isomorphism by the
matching argument above. Thus the induced relation is extensional.
For well-foundedness take the inverse image of any nonempty set
of representatives and choose a minimal vertex in a component
it meets. Its representative is minimal, since every predecessor
class is realized below that very vertex. On each component the
representative map is injective by distinctness of cone classes
and carries every cone isomorphically onto the corresponding cone.
The desired predecessors are now the representatives of the
component tops. If a vertex already has exactly these predecessors,
take its cone. Otherwise adjoin $P(1,0)$ with these predecessors
and take its cone. The result represents $X$, including the case
$X=\varnothing$.

The bound is attained. Order a tagged copy of $D_*$ by the fixed
well-order and put a fresh point above every old point. The cones
of the old points represent the distinct proper initial segments.
Pairing each double singleton with the corresponding cone class
gives an outer bijection onto the extension of the new top's class.

\Needspace{6\baselineskip}
\subsection{The small sets inside the graph model}

Put $M=(\mathcal B,E)$. Form the graph of membership on $\V$,
putting a new top above all small vertices. The top may be $\V$
itself, since small Foundation precludes $\V\in\V$. The edges
$P(x,y)$ for small $x\in y$ form an outer set by the independent
typing of occurrences of small variables. Small Foundation applies
to the predicate of belonging to any given outer set of vertices.
This proves well-foundedness. Extensionality holds also at the top,
since no small set contains every small set.

Write $U$ for the class of this graph and $\hat x$ for the class
of the cone at a small vertex $x$. We have
\[
  \ex(U)=\{\hat x:x\in\V\},\qquad
  \ex(\hat x)=\{\hat y:y\in x\}.
\]
The map $x\mapsto\hat x$ is injective and has an outer graph. In
$P(x,\hat x)$ the occurrence of $x$ paired with the cone class can
be given type two independently of its occurrence at type zero as
a vertex. Moreover, if $b\subseteq^M\hat a$, full small Separation
on $a$ gives the small set
\[
                 c=\{x\in a:\hat x\,E\,b\}.
\]
Then $b=\hat c$ by extensionality of $E$. Hence the small copy is
transitive in $M$ and computes power sets correctly. In particular
$\hat\omega$ is inductive in $M$.

The arguments of $E$ have the same type. Thus every fixed pure
formula over $M$ has a stratified translation with all its object
variables at one type. In particular, for a relation total on
$\ex(a)$, choose the first witness in the outer well-order for each
argument. The resulting outer graph has range of size at most
$\Delta$, so \eqref{g:size} represents that range in $M$. This
proves pure Collection, one formula at a time. The same criterion
gives Separation, Empty Set and Pairing. For Union use the bound on
all the cone classes of a representative. Foundation follows from
well-foundedness of $E$, and $\hat\omega$ supplies Infinity. Intersect
any inductive set of $M$ with $\hat\omega$ by Separation. The
intersection comes from an inductive subset of the small $\omega$,
so it equals $\hat\omega$. Thus $\omega^M=\hat\omega$.

For $a,b\in M$ an outer relation on $\ex(a)\times\ex(b)$ is
represented in $M$ by replacing each outer pair with the
corresponding Kuratowski pair of $M$. This replacement is stratified
since the internal pair and its two entries have the same outer
type. There are at most $\Delta$ pairs. Indeed the twice lifted injection sends
$P(\{\{u\}\},\{\{v\}\})$ to $\{\{P(u,v)\}\}$ for $u,v\in D_*$. Conversely any internal
relation on $a,b$ reads out as an outer relation. Restricting the
outer well-order now gives internal well-orders, completing the
verification of $\Zm$ (cf.~\cite[Corollary 5.7]{McK}). In particular,
\[
   M\models |a|\le |b|
        \quad\Longleftrightarrow\quad
         |\ex(a)|\le |\ex(b)|.
\]
Taking the internal cardinal of an object attaining the bound in
\eqref{g:size} gives a largest cardinal $\lambda$ in $M$, with
$|\ex(\lambda)|=\Delta$.

\Needspace{6\baselineskip}
\subsection{The image of the singleton lift}

Replace each vertex of a representative by its singleton, carrying
the edges along. Denote the operation on graph classes by $j$
\cite[\S2.9]{Sol}. Lifting and lowering isomorphisms gives a
well-defined injection. Since the operation preserves cones,
\begin{equation}\label{g:lift}
   \ex(ja)=\{jx:x\,E\,a\},\qquad
   |\ex(ja)|=T|\ex(a)|.
\end{equation}
In the second equality the outer bijection is $\{x\}\mapsto jx$.
The type of $jx$ is one higher than that of $x$. On small vertices
the singleton map itself has an outer graph by independent typing.
Extending it by the pair of the two tops identifies the graph of
$U$ with its lift. Restriction to each cone gives
\[
                 jU=U,\qquad j\hat x=\hat x\quad(x\in\V).
\]

By \eqref{g:lift}, $j$ is a membership isomorphism onto a transitive
image. The image also contains every $M$-subset $b$ of any $ja$.
Indeed the outer set
\[
                      \{x\in\ex(a):jx\,E\,b\}
\]
exists by placing $b$ one type above $x$. Its size is at most
$\Delta$, so it equals $\ex(c)$ for some $c$, whence $jc=b$.
In particular the image computes well-orders and cardinal comparisons
correctly. Products are absolute by transitivity, and all the
subsets of these products that could witness a comparison are
available in the image.

Let $\mu=j\lambda$. This is a cardinal of $M$. The key point is
that $M$ can form $\Pow^M(\mu)$. Let $B$ be the outer set of all
$b\in\mathcal B$ with $b\subseteq^M\mu$. The map
$\{b\}\mapsto\ex(b)$ injects $\iota''B$ into the outer power set of
$\ex(\mu)$. For any outer set $X$, the map $Y\mapsto\{\bigcup Y\}$
is a type-preserving bijection from $\Pow(\iota''X)$ to
$\iota''\Pow(X)$. Since $|\ex(\mu)|=T^3|D_*|$, we obtain
\[
   T|B|\le |\Pow((\iota^3)''D_*)|
          =T^3|\Pow(D_*)|
          \le T^3|D_*|=T\Delta .
\]
The last inequality uses $\Pow(D_*)\subseteq D_*$. Reflecting the
comparison through $T$ gives $|B|\le\Delta$. By \eqref{g:size} the
power set exists in $M$, and Cantor's theorem yields $\mu<\lambda$.

We can now describe the entire image. In $M$ put
\[
 H_{\le\mu}^M=\{x:|\tc(\{x\})|\le\mu\}.
\]
The image is contained in this class by transitivity and the size
bound given by its own largest cardinal $\mu$. For the converse,
code the transitive closure of $\{x\}$, with $x$ marked, by a
pointed membership relation on a subset of $\mu$. The field and
relation belong to the image by subset closure, and the marked
index belongs to it by transitivity. The image sees a well-founded
extensional relation and can perform its Mostowski collapse by
pure Collection and Separation. This is still a collapse in $M$,
so uniqueness identifies the value at the marked point with $x$.
Thus $j[M]=H_{\le\mu}^M$. In particular, every object in the image
has a power set in $M$, by transport from $\Pow^M(\mu)$.

\Needspace{5\baselineskip}
\begin{proposition}\label{g:package}
The theory $\FS_i$ interprets a structure $(M,j)$ with the following
properties, collectively denoted by $\TT_i$. Its pure reduct
satisfies $\Zm$ and has a largest cardinal $\lambda$. There is an
uncountable regular strong limit cardinal $\kappa$ with
$U=V_\kappa$ such that
\[
 \begin{gathered}
    \kappa<\mu=j\lambda<\lambda,\qquad \Pow(\mu)\text{ exists},\\
    j:M\cong H_{\le\mu}^M,\qquad
    jU=U,\qquad j\!\upharpoonright U=\mathrm{id}.
 \end{gathered}
\]
Condition \textup{(L0)} holds for definitions in the expanded
language with arbitrary parameters. For $i=1$, \textup{(L1)} holds
in this language as well. The interpretation identifies the original
small universe with $U$, including their arithmetic.
\end{proposition}

\begin{proof}
It remains to identify the height of the small copy and check the
two schemes. In $M$ let $\kappa=\Ord^M\cap U$. By transitivity
this is the ordinal of all small ordinals, and $\kappa>\omega$.
If a function in $M$ from a smaller ordinal were cofinal in
$\kappa$, pull it back along $x\mapsto\hat x$. Small Replacement
would give a small set of ordinals containing all its values.
The successor of their union would be a small strict upper bound.
This proves both initiality and regularity. Correctness of the
small power sets and the existence of small well-orders give the
strong limit condition.

The small hierarchy functions are correct in $M$ by the same power
set calculation. Pure Collection in $M$ assembles their unique
initial segments below $\kappa$. Their levels exhaust the small copy,
so $V_\kappa=U$. Since every ordinal below $\kappa$ is fixed,
\eqref{g:lift} gives $j\kappa=\kappa$. In particular
$\kappa\ne\lambda$, and applying $j$ to $\kappa<\lambda$ yields
$\kappa<\mu$.

Every formula involving $j$ translates to a formula of the full
language of $\FS_i$. For \textup{(L0)} pull back a definable partial
map on a member of $U$ and apply small Replacement to the map
sending each argument where it is defined to the pair of that
argument and its value. The copy of the resulting small set is the
required graph. For \textup{(L1)} apply \eqref{e:trace} to the
pullback of the definition. Intersect the resulting object with
$\V$ and take its image under the outer graph of $x\mapsto\hat x$.
This outer subset of $\ex(U)$ has a representative by \eqref{g:size}.
Finally the isomorphism of the small copy preserves the natural
numbers, the arithmetic operations and the coding of finite strings.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Finding a moved ordinal with enough ranks above it}

We now work in $\TT_i$. A formula about the image of $j$ can be
written by relativizing quantifiers to $\exists y\,(x=jy)$.
Transitivity gives the identity
\[
                          jx=\{jy:y\in x\}
\]
as a statement about members. We shall use neither a set graph for
$j$ on arbitrary domains nor elementarity from $M$ to $M$.

Two kinds of induction will be needed. Pure formulas admit
transfinite induction in $M$. For formulas involving $j$ we have
induction on $\omega$ by applying \textup{(L0)} to partial identities
on $\omega$. In particular, for a definable rule with a unique
next value at every admissible stage, we can prove existence and
uniqueness of a table of any internally finite length. In the
inductive step one appends a single entry by Pairing and Union.
The values themselves can have arbitrarily high rank.

\Needspace{5\baselineskip}
\begin{lemma}\label{g:fixed}
If $j\xi=\xi$ for every ordinal $\xi\le\beta$, then the hierarchy
through $\beta$ exists in $M$ and $jV_\xi=V_\xi$ for all $\xi\le\beta$.
There is an ordinal $d$ with $jd\ne d$ for which the hierarchy
through $d+\omega\cdot4$ exists.
\end{lemma}

\begin{proof}
For $\xi\le\beta$ consider the pure assertion that the hierarchy
through $\xi$ exists. Whenever it holds, applying $j$ to a witnessing
function gives a hierarchy through $j\xi=\xi$ in the image.
Transitivity and closure under subsets make the recursion clauses
correct in $M$. Uniqueness fixes the function and its value at $\xi$.
This value therefore has a power set in $M$, which supplies the
successor step for the pure assertion. The initial level is empty.
At a limit, pure Collection gives the earlier functions and their
union determines the hierarchy up to the limit, where one takes the
union of the levels. This proves the first assertion.

We cannot simply take a least moved ordinal. Instead, let $G(\eta)$
be the pure assertion that the hierarchy through $\eta+\omega\cdot4$
exists, and suppose that $G(\eta)$ implies $j\eta=\eta$ for all
$\eta$. If $G$ holds below $\beta$, every member of $\beta$ is fixed,
so $j\beta=\beta$. All ordinals from $\beta$ through
$\beta+\omega\cdot4$ are then fixed as well. The offsets are small,
and ordinal addition is absolute for the image because an isomorphism
of the concatenation with an ordinal remains such an isomorphism in
$M$. The first assertion now gives $G(\beta)$. Pure transfinite
induction on $G$ would fix every ordinal, contrary to $j\lambda<\lambda$.
\end{proof}

Fix such a $d$ and a well-order $\triangleleft$ of
$L=V_{d+\omega\cdot4}$. We shall repeatedly need a moved member
of a moved $x\in L$. Both $x$ and $jx$ are available as parameters
for pure Separation. If $x\setminus jx$ is nonempty, take its
$\triangleleft$-least element. Otherwise take the
$j(\triangleleft)$-least element of $jx\setminus x$ and return its
unique preimage in $x$. The second order well-orders $jL$ in $M$
by subset closure of the image. In either case the selected member
of $x$ must be moved. This rule avoids forming the set of all moved
members of $x$.

\Needspace{6\baselineskip}
\subsection{A descent through strong limit cardinals}

Passing to a moved member of an ordinal decreases the ordinal, but
it may leave its cardinality unchanged. To force a larger decrease,
we first recode the ordinal by a well-order on a union of iterated
power sets. A moved point of this code will lead to a moved ordinal
below the base of the iteration.

\Needspace{5\baselineskip}
\begin{lemma}\label{g:descent}
A single formula with parameters in $(M,j)$ defines, term by term,
a strictly decreasing sequence of strong limit cardinals
$\gamma_n>\kappa$ with $\gamma_0^+<d$. Every internally finite
initial segment has a table in $M$.
\end{lemma}

\begin{proof}
Start with $d_0=d$. Given a moved ordinal $e=d_n\le d$, set $s=|e|$.
We have $s>\kappa$. Otherwise a well-order of type $e$ on a subset
of $\kappa$ would have fixed field and fixed relation, since all
ordinals below $\kappa$ and all their ordered pairs are fixed.
Applying $j$ to an order isomorphism would give an isomorphism
of the same well-order with $je$, contradicting uniqueness of order
type.

For each cardinal $u$ with $\kappa\le u\le s$, put
\[
 A(u)=\bigcup_{m<\omega}\bigl(\{m\}\times\Pow^m(u)\bigr),
 \qquad
 B(u)=|A(u)|=\sup_{m<\omega}|\Pow^m(u)|,
\]
where $\Pow^0(u)=u$. The iterations exist by pure recursion.
Indeed $\Pow^m(u)$ has rank at most $d+m$, so $A(u)$ has rank
at most $d+\omega$, and the fields, relations and order isomorphisms
with $e$ needed below all lie in $L$. The last equality follows by
Choice and infinite cardinal multiplication. The cardinal $B(u)$
is strong limit. Each smaller ordinal injects into some finite
stage, and transport from the next stage supplies its power set
with size strictly below $B(u)$.

Choose the least cardinal $u$ in the indicated interval with
$B(u)\ge s$. This is a pure minimization and $s$ itself qualifies.
Take the $\triangleleft$-least code, including its field, of a
well-order of type $e$ on a subset of $A(u)$. The code is moved
by uniqueness of order type. If the field is moved, apply the
preceding rule to it. Otherwise apply the rule to the relation
to obtain a moved ordered pair and take its first moved coordinate.
In either case we have a moved $(m,z)\in A(u)$. Since $jm=m$,
the element $z\in\Pow^m(u)$ is moved. Another $m$ applications
of the rule give a moved ordinal $d_{n+1}<u$. This last iteration
uses expanded induction on $\omega$, so it works also for
nonstandard $m$.

Write $s_n=|d_n|$. We have $\kappa<s_{n+1}<u$. By the minimal
choice of $u$ we obtain the required gap
\[
                    s_{n+1}\le B(s_{n+1})<s_n.
\]
The entire step is single-valued. Expanded induction gives its
finite tables, and $\gamma_n=B(s_{n+2})$ decreases strictly.
Finally $\gamma_0<s_1<s_0\le d$, so the least cardinal above
$\gamma_0$ exists by searching up to $s_1$, and it is below $d$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{What ordinal addition detects in the cut}

With the cardinals of Lemma~\ref{g:descent}, define $b_0=0$ and
$b_{n+1}=b_n+\gamma_n$ by finite tables and put
\begin{equation}\label{g:W}
             W=\{x:\exists n\in\omega\ (x\in V_{b_n}^M)\}.
\end{equation}
For $n>0$ the finite sum $b_n$ has cardinality $\gamma_0$ in $M$.
Thus every endpoint lies below $\gamma_0^+<d$ and the levels in
\eqref{g:W} exist. All parameters of the construction, including
those outside $W$, are available when relativizing a formula to
this domain in $(M,j)$.

\Needspace{5\baselineskip}
\begin{proposition}\label{g:cut}
The cut $W$ with its given $\kappa$ interprets $\CC_i$ in $\TT_i$.
Consequently $\FS_i$ interprets $\CC_i$ with the original small
domain identified with $V_\kappa^W$.
\end{proposition}

\begin{proof}
The cut is transitive and contains every $M$-subset of each of
its elements. Above any ordinal of the cut there is room in the
cut for any fixed finite number of rank steps. Thus Pairing, Union,
Power Set, transitive containment and the existence of well-orders
hold there. For example, a well-order on a set in a given level
lies at most finitely many ranks higher. Extensionality, set
Foundation and bounded Separation follow by transitivity and
bounded absoluteness. For each ordinal of the cut the corresponding
hierarchy function also lies in the cut by its finite rank overhead.
Its power set steps are correct, so these are the levels of $W$
and they exhaust $W$. Already $\gamma_0$ is strong limit above
$\kappa$. The first block thus contains $U$, $\omega$, $\kappa$
and $\kappa^+$, together with the power sets and comparison maps
needed to verify $\Base$ and the reflection points.

Now fix $\alpha\in\Ord^W$. Expanded induction gives the least $n$
with $\alpha<b_{n+1}$. Write $\alpha=b_n+\xi$ in $M$, with
$\xi<\gamma_n$. As an infinite initial ordinal $\gamma_n$ absorbs
$\xi$ on the left. Hence in $M$
\[
   \alpha+\gamma_n=b_{n+1},\qquad
   \alpha+\gamma_n+\gamma_n=b_{n+1}+\gamma_n .
\]
The first order type lies in $W$, as does its witnessing
isomorphism. The second exceeds every $b_m$. In fact for $m>n+1$
the tail of $b_m$ after $b_{n+1}$ is a finite sum of cardinals
at most $\gamma_{n+1}$. Its cardinality is at most $\gamma_{n+1}$,
so its order type is less than $\gamma_n$. An ordinal and an
isomorphism in $W$ for the second sum would still witness its
order type in $M$, which is impossible. The witnesses to the strong
limit property of $\gamma_n$ lie in $W$ by rank. This proves
\eqref{e:A} with witness $\gamma_n$.

Finally, a definition over $W$ with parameters in $W$ translates
by \eqref{g:W} to a definition in $(M,j)$. Both structures have
the same $U=V_\kappa$. A partial map from $a\in U$ to $U$ defined
over $W$ therefore has its graph in $U$ by \textup{(L0)} in
$(M,j)$. For $i=1$ a definable subclass of $U$ has a set
representative in $M$ by \textup{(L1)}, and every such subset of
$U$ lies in $W$. Lemma~\ref{l:local} applied inside $W$ gives
$\Rdef(\theta_i)$.
\end{proof}

The length of the block containing $\alpha$ now satisfies a test
in the pure language of $W$. One copy can be added to $\alpha$,
and a second cannot. We shall see that this test determines the
length uniquely. In $M$ both sums exist, but collecting the block
lengths in an indexed set would give a nonempty set of ordinals
without a least element.

\Needspace{6\baselineskip}
\section{From ordinal sums to homogeneous sequences}\label{sec:partition}

A homogeneous set for one arity may have to be thinned to obtain
homogeneity at the next. Even if this can be done at every finite
stage, the intersection may be empty. We shall retain just one ordinal
from each stage. It measures how far a tuple can be extended, and
will let us choose the entries of a single sequence in order.

We work over $\Base$ with either local scheme. In particular, induction
on $\omega$ is available for arbitrary formulas. Finiteness always
refers to the natural numbers of the model.

\Needspace{6\baselineskip}
\subsection{The complexity of a sequence}

The partition assertion will quantify over definitions of sequences.
We first specify the satisfaction predicates used for this purpose.
A tuple from $X$ is a function from some $n\in\omega$ to $X$. The
space of such tuples is a set by bounded Separation in
$\Pow(\omega\times X)$. We use finite strings over a tagged alphabet
for formulas and terms, including a letter for each named parameter.
The parse of a string, and a computation on its parse tree, can be
recorded by finite tables. In $\Zm$, finite powers and their union
over $\omega$ exist by recursion and Collection.

\Needspace{5\baselineskip}
\begin{lemma}\label{l:tables}
A set structure in a set language has a set satisfaction relation
for all formula codes and finite assignments. For a variable code of
a bounded membership formula and a tuple of arbitrary sets, truth has
both a strict $\Sigma_1$ and a strict $\Pi_1$ definition on valid inputs.
\end{lemma}

\begin{proof}
For the first assertion use assignments covering all variable indices
of the formula, with unused entries allowed. Put all formula--assignment
pairs in one set $S$. A partial truth table through any given depth
belongs to $\Pow(S)$. Its clauses are bounded tests with these spaces
as parameters. In particular, a quantifier ranges over the given
domain, and the value of a term is witnessed by a finite list of
domain elements at its nodes. Induction on depth gives a table at
each stage and agreement on overlaps. The union of the valid tables
is obtained by bounded Separation in $S$. In $\Zm$ the same tables
can instead be built successively by Separation and collected by
recursion on $\omega$.

For bounded membership formulas there is a way to check an answer
without the space $\Pow(S)$ as a parameter. A certificate gives a
transitive set containing the arguments and $\varnothing$,
a parse of the input and
a table for its subformulas on this set. Include the assignment
spaces in the certificate. Starting with the empty assignment, require
that each row at the next length extend an old row by one element
and that every such extension occur. Both checks are bounded in the
supplied spaces. Require lengths through the largest variable index
plus one, or through zero for a variable-free input. The truth
clauses are bounded as well. At a bounded quantifier
one inspects just the elements of the appropriate entry.

For the arithmetic part, include a finite initial segment containing
the indices used and the finite computation decoding the formula
number over a fixed alphabet. The individual steps have bounded
checks. An ordinal is finite if it and all its elements are either
zero or successors. Thus the whole certificate, including the records
of these checks, can be verified by a bounded formula. Transitive
containment and the first construction supply a certificate. Two
transitive domains give the same answers whenever the assignments
agree on the free variables of the current subformula. This follows
by induction, since the domains agree on all members of each bound.
Unused assignment entries need not coincide. Existence of an accepting certificate and acceptance by
every valid certificate therefore give the two definitions.
\end{proof}

Write $B(e,p,n,x,s,t)$ for the universal certificate test for the
bounded formula of code $e$ at $(p,n,x,s,t)$. Put
\[
        G_{e,p}(n,x)\quad\Longleftrightarrow\quad
                 \exists s\,\forall t\ B(e,p,n,x,s,t).
\]
The universal certificate quantifier joins the block beginning with
$t$. Thus $G$ is strict $\Sigma_2$. If $G_{e,p}$ defines a function
on $\omega$ with unique values in $q$, its complement on
$\omega\times q$ is given by
\[
                 \exists x'\in q\ (x'\ne x\land G_{e,p}(n,x')).
\]
Moving $x'$ into the first block gives a second strict $\Sigma_2$
test. This is the sense in which the graph is $\Delta_2$.

\Needspace{5\baselineskip}
\begin{definition}\label{d:partition}
For $\mu=2$ or $\kappa$, the sentence $\DD_\mu$ asserts the existence
of an initial ordinal $q>\kappa$ with the following property. For each
set coloring $f:[q]^{<\omega}\to\mu$ there are a bounded formula code
$e$ and a set $p$ such that $G_{e,p}$ on $\omega\times q$ gives
exactly one value $a_n$ for each $n$. These values satisfy
$a_n<a_{n+1}$ and
\[
     f(\{a_{i_1},\ldots,a_{i_m}\})
       = f(\{a_{j_1},\ldots,a_{j_m}\})
\]
for every $m\in\omega$ and every two increasing $m$-tuples of indices.
\end{definition}

To read the display as a formula, supply the outputs for the two finite
lists and test them by $G_{e,p}$. Induction gives all such lists,
including those of nonstandard finite length. Neither the graph on
$\omega$ nor its range has to exist as a set. We use $f(s)$ also for
the color of the range of an increasing tuple $s$.

\Needspace{6\baselineskip}
\subsection{A finite partition estimate}

We need the size of the domain required at a single stage. The
following proof of the finite Erd\H os--Rado relations \cite{ER}
also specifies which power sets are used when we work in $\Zm$.

\Needspace{5\baselineskip}
\begin{lemma}\label{l:er}
Let $\gamma$ be a strong limit initial ordinal, $\eta<\gamma$ an
infinite cardinal and $1\le m<\omega$. Then
\[
       \beth_{m-1}(\eta)^+\longrightarrow(\eta^+)^m_\eta,
       \qquad \beth_0(\eta)=\eta,\quad
       \beth_{j+1}(\eta)=2^{\beth_j(\eta)}.
\]
In particular every coloring of the $m$-subsets of a set of size
$\gamma$ in at most $\eta$ colors admits a homogeneous set of size
$\eta$. The estimate holds also in $\Zm$ when the indicated power
sets below $\gamma$ exist.
\end{lemma}

\begin{proof}
Each power set in the finite tower injects into an ordinal below
$\gamma$. Search up to this bound for its cardinal and, by Cantor's
theorem, for the successor of the preceding cardinal. In $\Base$
all comparison graphs can be bounded using the spaces of relations
between $\gamma$ and $\Pow(\gamma)$ and on $\gamma$ itself.
Induction on $\omega$ gives the finite towers. To bound the
successor at the top we use one further power set below $\gamma$.

The case $m=1$ follows by choosing injections into $\eta$ of all
color classes if each has size at most $\eta$, contradicting
$\eta\cdot\eta=\eta$. Take the first injections in a well-order
of the space of graphs, or use Collection and choice in $\Zm$.
For the step from $k$ to $k+1$ put
$\lambda=\beth_{k-1}(\eta)$ and $\rho=(2^\lambda)^+$. Given
$f:[\rho]^{k+1}\to\eta$, fix $\zeta<\rho$. Choose points successively
in $\zeta+1$. At each stage take the least $x$ above all preceding
points such that
\[
        f(u\cup\{x\})=f(u\cup\{\zeta\})
            \qquad\text{for every $k$-set $u$ of preceding points}.
\]
Stop upon choosing $\zeta$ or after $\lambda^+$ choices. Until then
$\zeta$ itself is available. This is a bounded recursion with graphs
in $\Pow(\lambda^+\times\rho)$ in $\Base$. Ordinary recursion suffices
in $\Zm$.

Suppose every search reaches its endpoint at a position
$\xi<\lambda^+$. Record $\xi$ and the colors obtained by adjoining
$\zeta$ to the $k$-sets of earlier points, indexed by $[\xi]^k$.
This record determines $\zeta$. Replay the least-choice rule without
the upper bound $\zeta$, using the recorded colors. At each step
through position $\xi$ the original choice is still available and
no smaller point could work, since it would also have met the old
upper bound.

There are at most $2^\lambda$ records. Fix an injection of
$\lambda^+$ into $\Pow(\lambda)$ and choose injections
$i_\xi:\xi\to\lambda$ simultaneously for $\xi<\lambda^+$.
The sorted $k$-tuples, together with their colors, can be coded in
$\lambda$ using $i_\xi$ and iteration of a fixed pairing on
$\lambda$. One subset of $\lambda$ therefore records the graph
of colors. Use two disjoint tags to combine it with the code of
$\xi$. This would inject $\rho$ into $\Pow(\lambda)$, a contradiction.
In particular the argument in $\Zm$ has not used a power set of
$\rho$.

On the resulting sequence of length $\lambda^+$, all later points
give the same color when adjoined to a fixed $k$-set of earlier
points. This common color defines a $k$-ary coloring in $\eta$
colors. The induction hypothesis gives the desired homogeneous
set of size $\eta^+$ on the sequence. For the last assertion about
a domain of size $\gamma$, restrict the input to the indicated
smaller cardinal and thin the output to size $\eta$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Choosing a branch one entry at a time}

In $\CC_i$ the witness to \eqref{e:A} at $\alpha$ is unique. Indeed,
if $\gamma<\rho$ were two witnesses, the concatenation of two copies
of $\gamma$ would be isomorphic to an initial segment of $\rho$.
Assign successive least unused positions in $\rho$ along this order.
Its size is $\gamma$ by Lemma~\ref{l:bounded}, so the bounded recursion
cannot exhaust $\rho$. Restriction of the isomorphism for
$\alpha+\rho$ would then give an ordinal for
$\alpha+\gamma+\gamma$.

Write $g(\alpha)$ for that unique witness. Define by finite histories
\[
           b_0=0,\qquad \gamma_n=g(b_n),\qquad
           b_{n+1}=b_n+\gamma_n .
\]
If $\gamma_{n+1}\ge\gamma_n$, restriction of the next successful sum
would give the failed sum at $b_n$. Thus
$\gamma_{n+1}<\gamma_n$ at every stage, and each $\gamma_n$ is a
strong limit above $\kappa$. The local scheme gives induction for the
existence and uniqueness of these histories. A set of all the
$\gamma_n$ would have a least member.

\Needspace{5\baselineskip}
\begin{proposition}\label{p:tree}
For $i=0,1$ one has $\CC_i\vdash\DD_\kappa$. A single formula code
works for every coloring.
\end{proposition}

\begin{proof}
Set $q=\gamma_1$ and let $f:[q]^{<\omega}\to\kappa$ be a set coloring.
Form the tree $T$ of increasing finite tuples in $q$ homogeneous for
$f$ at every arity up to their length. A node may survive many stages
of deleting terminal nodes. Compute these stages only through $q$,
by the rules
\[
 \begin{aligned}
 T_0&=T,\\
 T_{\xi+1}&=\{s\in T:\exists x<q\
                  (s^\frown\langle x\rangle\in T_\xi)\},\\
 T_\delta&=\bigcap_{\xi<\delta}T_\xi
                       \qquad(\delta\text{ a nonzero limit}).
 \end{aligned}
\]
The table is a subset of $(q+1)\times T$, and the power set of
this product bounds the recursion of Lemma~\ref{l:bounded}.
The stages decrease, by induction using this table. For $s\in T$
and $u\le q$ put
\[
                  d_u(s)=\max\{\xi\le u:s\in T_\xi\}.
\]
The maximum exists by the limit clause. Give $s\notin T$ a separate
symbol in place of this value.

Put $u_n=\gamma_{n+2}$, $D_0=q$ and
$r_0=d_{u_0}(\varnothing)$. Well-order $\Pow(q)$ once. At stage
$n\ge1$ color the increasing $n$-tuples from $D_{n-1}$ by
\[
                          (f(s),d_{u_n}(s)).
\]
The domain $D_{n-1}$ has size $\gamma_n$, and the number of colors
is at most $u_n<\gamma_{n+1}$, even with the extra symbol.
Lemma~\ref{l:er} with target $\gamma_{n+1}$ gives a homogeneous
$D_n\subseteq D_{n-1}$ of that size. Take the first in our well-order.
All its $n$-tuples belong to $T$, since their shorter subtuples were
made homogeneous at earlier stages. Let $r_n$ be their common second
coordinate.

The reason for truncating at a different ordinal at each stage is the
inequality
\begin{equation}\label{e:truncated-ranks}
                           r_{n+1}<r_n .
\end{equation}
If $r_n=u_n$, the inequality follows from $r_{n+1}\le u_{n+1}<u_n$.
Otherwise take an $(n+1)$-tuple of $D_{n+1}$ and its prefix $s$ of
length $n$, possibly empty. Then $s\notin T_{r_n+1}$. Its extension
cannot belong to $T_{r_n}$, which again gives \eqref{e:truncated-ranks}.

We can now drop the requirement of staying in the sets $D_n$.
Start with $s_0=\varnothing$. Given $s_n\in T_{r_n}$, put
\[
     a_n=\min\{x<q:s_n^\frown\langle x\rangle\in T_{r_{n+1}}\},
       \qquad s_{n+1}=s_n^\frown\langle a_n\rangle.
\]
Indeed $s_n\in T_{r_{n+1}+1}$, so the set of candidates is nonempty.
This proves the induction invariant. Two tuples of indices occur in
a common finite history, whose final node lies in $T$. They therefore
give the required equality of colors.

It remains to bound the complexity of the test $a_n=x$. Put into
$p$ the coloring, $\gamma_0$, a table of strong limits through
$\gamma_0$, the well-ordered space $\Pow(q)$, the tuple and cardinal
comparison spaces, and the derivative table. The strong limit table
is obtained by bounded Separation using the power sets of initial
segments of $\gamma_0$ and the spaces of injections, all bounded in
fixed power sets.

For the query $a_n=x$, existentially supply a history with
$\ell=n+4$ sum steps. Start with $b_0=0$, require the prescribed
$\gamma_0$ and $\gamma_1=q$, and check each $\gamma_j$ against
the table of strong limits above $\kappa$. Include the endpoints
$b_{j+1}$ and the isomorphisms for the successful sums. The last
cap needed is $u_{n+1}=\gamma_{n+3}$. Supply $D_0,\ldots,D_{n+1}$,
their truncated ranks and the branch through $s_{n+1}$, with last
entry $x$. These checks are bounded. In particular, to test that
no earlier subset qualifies as $D_j$, range over the well-ordered
$\Pow(q)$ and use the supplied graph spaces for size comparisons.
The minimum defining a branch entry uses only the derivative table.

The remaining requirement, for a history with $\ell$ sum steps, is
\[
      \forall z\ \forall j<\ell\quad
          \neg\operatorname{IsoSum}(z,b_j,\gamma_j,\gamma_j).
\]
Here $z$ codes an ordinal and an order isomorphism of the tagged
three-block sum onto it. Checking the field, the order, the graph
and ordinalhood takes only bounded quantifiers in the supplied data.
One universal variable therefore suffices for all failures. The entire
test has the form $\exists s\,\forall t\,\psi_0$ for a fixed bounded
$\psi_0$. Lemma~\ref{l:tables} puts it in the form of
Definition~\ref{d:partition}. In particular, the computation of an
entry never calls for a set of all the truncated ranks.
\end{proof}

\Needspace{6\baselineskip}
\section{Recovering the stratified systems}\label{sec:reverse}

A shift of indiscernibles will implement a change of type by one.
A formula mentions only finitely many indices. To test it we need
the type of a tuple of that length, and the answer must agree with
the one obtained after adjoining further indices. This observation
lets us use the Ehrenfeucht--Mostowski construction \cite{EM} when
the homogeneous sequence is given only by a definition.

\Needspace{6\baselineskip}
\subsection{Terms and their supports}

Equip a nonempty set structure $\mathcal A$ with a well-order included
in its language. For each formula in this language with a designated
witness variable and an ordered list of argument variables, add a
function returning the first witness, with the first element as
default. Lemma~\ref{l:tables}
gives these graphs simultaneously by searching the satisfaction
table. One round of this expansion suffices. A formula involving the
new functions can be expressed in the original language by assigning
a fresh variable to each term node and imposing its defining graph
locally at each atom. This is a finite string operation, also for
internal codes. We use complete types in the expanded language.

Let $X$ be a linearly ordered set of possible generators in $\mathcal A$.
For each $m\in\omega$ let $p_m$ be the complete type of some increasing
$m$-tuple from $X$, with $p_0$ the theory of $\mathcal A$.
Assume that restricting $p_m$ to any $k$ increasing positions gives
$p_k$. We allow membership of a code $e$ in $p_m$ to be expressed
by a single formula in $(m,e)$ with parameters.

\Needspace{5\baselineskip}
\begin{lemma}[The term interpretation]\label{l:term}
The types interpret a structure $E$ generated by indiscernibles
$d_j$ indexed by $j\in\mathbb Z$. For each fixed formula its truth
on terms is decided by the type on the increasing union of their
supports. The shift $h(d_j)=d_{j+1}$ is an automorphism. In a
membership structure, if a set and all its elements have names, its
interpretation has exactly the named elements, all fixed by $h$.
When the types are given as a set, the structure and shift can be
formed as sets and the truth calculation holds uniformly for all
internal formula codes.
\end{lemma}

\begin{proof}
Use codes of finite terms in the generators. For a list $\vec t$
let $s$ enumerate its distinct generator indices in increasing
order. For an atomic formula $A$ let $A[\vec t;s]$ be the formula
obtained by substitution with each generator replaced by the
variable for its position in $s$. Let $\mathcal T(m,e)$ test
membership in $p_m$. Our atomic test is the fixed formula
\[
  \exists s\,\exists e\
  \bigl(\operatorname{Supp}(\vec t,s)\land
        \operatorname{Sub}(A,\vec t,s,e)\land\mathcal T(|s|,e)\bigr).
\]
The first two predicates check the ordered support and the code of
$A[\vec t;s]$ by finite string computations. This works for arbitrary
internal term codes. Coherence makes this test invariant
under enlargement of the support. Realize the union of the supports
in each proposed equality or substitution law by one tuple in
$\mathcal A$. The corresponding law in $\mathcal A$ shows that the
equality test is a congruence. Permitting the indices to shift in
either direction preserves all tests and gives mutually inverse maps.

For each fixed formula the same rule computes truth, by induction.
Check Boolean operations on a common support. For a node
$\exists y\,\psi(y,\vec v)$ first eliminate defined function symbols
in $\psi$ to get an original-language formula $\psi^\circ$.
If the existential test succeeds on $\vec t$, the term
$f_{\psi^\circ}(\vec t)$ witnesses it using the same support.
The function symbol depends only on the formula at the node, so
its code can be computed before any argument terms are supplied. Conversely, a witnessing term may
use more indices. Test its matrix on the enlarged support, introduce
the existential quantifier there and restrict to the old positions.
This proves the rule for a fixed formula even when the argument
terms have arbitrary internal finite length.

If a term belongs to a named set, realize its support once. Its value
is an element with a name. Equality to that name holds on this tuple
and hence belongs to the type. Conversely each named element belongs
to the interpreted set by $p_0$. Closed names are fixed by the shift.

With a set of types we can form the quotient of the term set by
Separation and Replacement in $\Zm$, or by bounded Separation in
its power set in $\Base$. The strings resulting from substitutions
and the finite computation traces lie in the corresponding spaces
of finite strings. Thus the induced operations are sets. Using
the satisfaction tables of the two structures the preceding induction
on formula complexity becomes a single internal induction. In the
definable case the congruence itself suffices for the interpretation.
\end{proof}

\Needspace{6\baselineskip}
\subsection{How many colors are needed?}

The complete type of a tuple has to decide formulas with many
different names. We first explain how to obtain this information
from a binary coloring. In $\PP_i(2)$ let $\lambda$ be the least
uncountable regular strong limit initial ordinal. Search up to
$\kappa$, bounding all tests by the spaces of subsets and relations
on $\kappa$ and the corresponding spaces of maps. Put
$U_0=V_\lambda$. When starting with $\PP_i(\kappa)$, we shall instead
take $\lambda=\kappa$.

In either case (L0) holds at $U_0$, and (L1) holds there for $i=1$.
Indeed, if $\lambda<\kappa$, then $U_0\in U$. Partial identities
on $U_0$ give all definable traces by (L0) at $U$. For a partial
map $a\rightharpoonup U_0$ with $a\in U_0$ the same scheme gives
a set graph. The proof of Lemma~\ref{l:bounded} at $\lambda$ gives
$|a|<\lambda$, so regularity bounds the ranks of the values below
$\lambda$ and puts the graph in $U_0$.

\Needspace{5\baselineskip}
\begin{lemma}\label{l:bad}
For the least such $\lambda$ there is a set coloring
$b:[\lambda]^{<\omega}\to 2$ with no homogeneous set of order
type $\omega$.
\end{lemma}

\begin{proof}
Expand $(V_\lambda,\in)$ by a well-order and constants for each
natural number, and Skolemize. The language is countable.
Assign each formula with its list of free variables a distinct
positive length at least the length of the list, by pairing the
formula code and the arity. At this length color an increasing
tuple of ordinals by the truth of the formula on its initial
coordinates. Give unused lengths color zero. The satisfaction
table makes this a set coloring.

If a homogeneous set of order type $\omega$ existed, any increasing tuple
from it could be extended on the right to the length assigned to
a given formula. Thus its increasing enumeration would consist
of indiscernibles for every internal formula code. Let $B$ be
their Skolem hull. The evaluation of terms on finite tuples gives
$B$ as a set, and the witness functions give elementarity. Evaluating
the same terms after advancing every index by one gives a set map
$k:B\to B$. More precisely, separate the hull in $V_\lambda$
and the graph in $V_\lambda\times V_\lambda$ in the ambient
theory using the term evaluation table. Neither set has to belong
to $V_\lambda$. As in Lemma~\ref{l:term}, merging supports proves
well-definedness and elementarity. This time the shift is only
required to be an embedding.

The graph of $k$ moves some ordinal. Take the least moved ordinal
$\epsilon$ of $B$, in the ordering inherited from $\lambda$.
All smaller ordinals in $B$ are fixed, so $k\epsilon>\epsilon$.
The named natural numbers and the definable $\omega$ are fixed.
If $B$ had a cofinal map $f:\rho\to\epsilon$ for some
$\rho<\epsilon$ in $B$, the map $k(f)$ would have the same domain
and the same values there, yet would be cofinal in $k\epsilon$.
All assertions about the domain and values here are relative to
$B$. In particular $B$ regards $\epsilon$ as an uncountable
regular initial ordinal.

For such a $\rho$, each subset of $\rho$ in the sense of $B$ is
fixed. Membership of every element of $\rho$ in that subset is
preserved, and extensionality in $B$ gives equality. The power set
object of $\rho$ is fixed as well. A surjection in $B$ from this
object onto $\epsilon$ is therefore impossible by the same argument.
To see the precise strong limit conclusion, compare a well-order of
the power set with $\epsilon$. Either the power set embeds into a
proper initial segment of $\epsilon$, or it maps onto $\epsilon$.
The comparison is valid in $B$ by elementarity. In $V_\lambda$ all
the relations used to compare these orders have ranks bounded by
a finite number of steps above $\max(\rho,\epsilon)$. This argument
does not require an ordinal type for the entire well-order.

Consequently $B$ regards $\epsilon$ as strongly inaccessible.
Elementarity transfers this assertion to $V_\lambda$, which is
correct about the subsets and maps in question by the same rank
bound. This contradicts the minimality of $\lambda$.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{l:colors}
For $q$ witnessing $\DD_2$ and $\lambda$ least as above, every
set coloring of $[q]^{<\omega}$ in $\Pow(\Pow(U_0))$ has a homogeneous
sequence as in Definition~\ref{d:partition}. For $q$ witnessing
$\DD_\kappa$ the same holds with $\lambda=\kappa$.
\end{lemma}

\begin{proof}
Start with $f$ taking values in the least $\lambda$. Use the length
coding of Lemma~\ref{l:bad} to combine two families of binary tests,
padding tuples on the right. For each $n>0$ test whether two
successive blocks of length $n$ have equal $f$-colors. For each
$n,m>0$ take $m$ successive blocks of length $n$ and apply $b$ to
the set of their $f$-colors. The blocks are successive within the
tuple chosen for the test. They may be widely separated along the
sequence.

Use $\DD_2$ for the combined coloring. If equality fails at arity
$n$, the disjoint blocks of length $n$ starting at indices
$0,n,2n,\ldots$ have pairwise distinct $f$-colors. The map from
the block number to its color has values in $U_0$. Hence (L0)
gives its graph as a set, even if the entries of the blocks lie
outside $U_0$. Its infinite range is homogeneous for $b$, by testing
arbitrary finite selections of blocks in a common finite history. Taking the first $\omega$
elements of that range by bounded recursion contradicts
Lemma~\ref{l:bad}. Thus separated blocks agree. Two arbitrary
$n$-tuples agree by comparison with a third block to their right.
The original definable sequence itself is homogeneous for $f$.

Since $|U_0|=\lambda$, we now have the assertion for colors in
$U_0$. For $\DD_\kappa$ and $\lambda=\kappa$ we arrive at this
point directly. To pass from $Y$ to $\Pow(Y)$, well-order $Y$ and
reserve one extra color, coding $Y$ with one additional point back
into $Y$. For a coloring by subsets of $Y$, compare successive
$n$-blocks at length $2n$. Record the extra color for equality
and otherwise the first point of the symmetric difference.
Give other lengths a constant color. On a homogeneous sequence
a disagreement would give three separated blocks whose colors
disagree pairwise at the same point of $Y$, which is impossible.
Comparison with a later block finishes this step as before. Both
$U_0$ and $\Pow(U_0)$ admit the extra point by shifting a copy
of $\omega$. Two applications give the result.
\end{proof}

\Needspace{6\baselineskip}
\subsection{The shift and the membership relation}

Fix the structure
\[
   \mathcal A=(V_q,\in,\triangleleft,U_0,\Pow(U_0),
                           (\dot x)_{x\in\Pow(U_0)}),
\]
where $\triangleleft$ is a well-order and $q$ witnesses the relevant
partition sentence. Transitivity ensures that
every element of $U_0$ has a name. For generators we use limit
ordinals in $(\lambda,q)$, taking at index $\alpha<q$ the marker
\[
                     \lambda+\omega\cdot(\alpha+1).
\]
These markers exist in the weak background. Assign successive least
unused positions in $q$ along the concatenation of $\lambda$ and
$q$ copies of $\omega$. Every proper initial segment has cardinality
less than $q$ by Lemma~\ref{l:bounded}, even if $q$ is singular.
The endpoints of the blocks are therefore given by a bounded
recursion.

Skolemize $\mathcal A$ and color a finite subset of $q$ by the
complete type of the corresponding markers in increasing order.
A string of names of subsets of $U_0$ is coded by a single subset
of $U_0$. Use a row for each position, with a tag recording the
presence of the row even when the named subset is empty. Natural
number tags also code the other symbols, and Skolem symbols can be
written out by their defining formulas. Thus formulas with listed
variables inject into $\Pow(U_0)$ and types into $\Pow(\Pow(U_0))$.
The coloring is a set by Lemma~\ref{l:tables}.

Apply Lemma~\ref{l:colors}. To answer a query about $p_m$, take the
first $m$ outputs of the definition and read the color of that
tuple. These finite lists exist by induction. Homogeneity makes
every increasing restriction agree with the corresponding shorter
type. Lemma~\ref{l:term} now gives $E$ and $h$.

Write $D_j=(V_{d_j})^E$ and $D=D_0$, reading sets of $E$ by their
extensions when they serve as domains. The hierarchy through a marker
exists in $V_q$, since its graph requires only finitely many further
rank levels. Transferring the properties of increasing markers gives
\[
       h(D_j)=D_{j+1},\qquad
       E\models\forall B\,(B\subseteq D_j\longrightarrow B\in D_{j+1}).
\]
Each $D_j$ is transitive and closed under pairing. By the assertion
about names in Lemma~\ref{l:term}, the interpretations of $U_0$ and
$\Pow(U_0)$ have exactly their original elements.

\Needspace{5\baselineskip}
\begin{proposition}\label{p:shift}
Both $\PP_i(2)$ and $\PP_i(\kappa)$ interpret $\FS_i$. In the latter
interpretation the small universe is the designated $U=V_\kappa$.
\end{proposition}

\begin{proof}
Let the objects of $N$ be the elements of $D$ and the small objects
those of $U_0$. Interpret $P$ by the Kuratowski pair in $E$, and put
\begin{equation}\label{e:newmem}
        x\in_N y\quad\Longleftrightarrow\quad
                  h(y)\subseteq D\ \land\ x\in h(y),
\end{equation}
where the right side is read in $E$ with its shift. Every $E$-subset
$B$ of $D$ belongs to $D_1$ and is represented in $N$ by
$h^{-1}(B)\in D$. Injectivity gives extensionality for nonempty
objects. The shift fixes $U_0$ and each small object. Membership in
these objects is unchanged. Moreover if a nonempty object represents
a subset of a small $a$, its image is a subset of $a$, hence itself
small and fixed. Including the designated empty set gives exactly the
old small power set. The same fixed elements give small unions,
pair sets, Infinity and the identity for $P$ on small inputs.

\smallskip
\noindent\emph{Stratified comprehension.}
Normalize the type of the variable being collected to zero. A large
variable of type $r$ now ranges over $D_r$, with old value $x$ replaced
by $h^r(x)$. Small variables and $U_0$ are fixed at every type.
Pairing commutes with the shift, so the translated value of any term
of type $r$ is its $h^r$-image. Equality therefore translates directly.
For $s,t$ of types $r,r+1$, applying $h^r$ to the right side of
\eqref{e:newmem} gives
\[
                t'\subseteq D_r\ \land\ s'\in t',
\]
where primes denote translated terms. All occurrences of the shift
have disappeared. Quantifiers over large variables translate by
the bijections $D\to D_r$, and small quantifiers keep their domain.

For any increasing realization of the finitely many markers in
$V_q$, and all allowed values of the parameters, the translated
formula selects a subset of the central level. This subset exists by
bounded Separation with the levels as bounds, or by restricting the
satisfaction table. Its rank is at most the central marker, so it
belongs to the next marker level. Include both markers in the support.
The assertion that such a subset exists for every parameter tuple
transfers to $E$ by Lemma~\ref{l:term}. Its inverse shift represents
the required extension in $N$.

\smallskip
\noindent\emph{Universal choice.}
In $E$ choose $f(X)\in X$ on the nonempty subsets of $D$ and form
\[
              G=\{P(X,\{f(X)\}):\varnothing\ne X\subseteq D\}.
\]
For the original markers, least choice in $\triangleleft$ gives
these witnesses, of rank at most finitely many steps above the central
marker. This assertion transfers to $E$. Since $G\subseteq D_1$
and $G\in D_2$, take $C=h^{-2}(G)\in D$. The two inverse shifts
account for membership in $C$ and the singleton in the choice axiom.
The guard in \eqref{e:newmem} holds because
$h(C)=h^{-1}(G)\subseteq D$. Since $\{z\}_N=h^{-1}(\{z\})$, we get
\[
        P(Y,\{z\}_N)\in_N C
           \quad\Longleftrightarrow\quad P(hY,\{z\})\in G .
\]
For nonempty $Y$ in $N$ use $z=f(hY)$. For an arbitrary second
coordinate $W$, the same calculation tests $P(hY,hW)\in G$.
Functionality of $G$ and injectivity of $h$ give functionality on all
objects.

\smallskip
\noindent\emph{Unrestricted small schemes.}
Any fixed formula of $N$ pulls back by \eqref{e:newmem} and the term
interpretation to an ambient formula, with representatives for its
parameters. Pull a definable partial function on the small universe
back along the names. By (L0) at $U_0$ its graph on any small input
set, hence its image, belongs to $U_0$. For Foundation take one
small witness and separate the predicate on a small transitive set
containing it. A minimal member of this trace is minimal for the
original predicate by transitivity. Finally, for $i=1$ the trace
on all of $U_0$ is a set by (L1) there. Its name is fixed by $h$
and represents that trace under \eqref{e:newmem}. This proves
\eqref{e:trace}.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Translating proofs}\label{sec:proofs}

The constructions so far take each given axiom to a theorem.
For equiconsistency we also need a uniform calculation on proofs.
We allow interpretations with auxiliary parameters $w$ satisfying
a fixed condition $A(w)$ for which the interpreting theory proves
$\exists w\,A(w)$. Thus a choice of cut need not be canonical.

\Needspace{5\baselineskip}
\begin{lemma}\label{l:conversion}
The proof translations in Propositions~\ref{g:cut}, \ref{p:tree}
and~\ref{p:shift} are verifiable in $\pa$. With $\kappa$ colors
the translations identify the small membership structures. With
two colors they identify the arithmetic structures.
\end{lemma}

\begin{proof}
Use proof codes that annotate a scheme instance by its defining
formulas, and a stratified instance also by its type assignment.
The annotations are part of our proof predicate. Their correctness
is checked by primitive recursion.
For instance the type conditions are equations for differences of
integers. Assign zero at one vertex of each connected component
and propagate the differences along a spanning tree. Check each
remaining edge and reject any conflict.

In the graph interpretation replace each membership atom by the
cone relation and restrict variables to graph types. Relativization
to \eqref{g:W} is a further fixed operation. For pure Separation
and Collection the predicate on graph types has a stratification
with all its object variables at one type, as an induction on the
parse shows. The proof uses that comprehension instance and the
fixed size argument at \eqref{g:size}. Each use of expanded small
closure inserts the corresponding small Replacement or trace
instance. For a list in \eqref{e:rp} first eliminate universal
quantifiers by negation, then form its subformula list and
a least-witness formula at each existential node. Apply the closure
proof of Proposition~\ref{g:cut} and the construction of
Lemma~\ref{l:local}. Induction through the list produces the proof
of agreement. For the passage from $\CC_i$ to the partition axioms,
the proof of Proposition~\ref{p:tree} is fixed, and a binary coloring
is also a coloring in $\kappa$ colors.

In the reverse interpretation the domain of term codes, congruence,
shift and atomic relations are fixed formulas once the parameters
are given. The induction of Lemma~\ref{l:term} produces a derivation
for each given formula. At each existential node it inserts the
Skolem term and the argument enlarging the support. For stratified
comprehension first translate by the finite type assignment as in
Proposition~\ref{p:shift}, then apply this derivation to the resulting
formula. For the unrestricted schemes substitute the entire pulled-back
predicate into (L0) or (L1). On the small domain the proofs of
agreement by names start with the atoms and extend by the connectives
and restricted quantifiers.

Each operation is a recursion on strings, finite lists or proof lines.
The invariant after each input line is a derivation of its
translation under $A(w)$. For open lines include the domain
conditions for the free variables as antecedents. Rename variables
in advance to keep
the entries of $w$ out of all generalization steps. At a scheme
line the corresponding syntax induction supplies this derivation.
Induction in $\pa$ verifies the output proof predicate, including
the variable conditions. When the conclusion has been identified
with a sentence independent of $w$, generalize over $w$ and use
$\exists w\,A(w)$. This applies in particular to a contradiction.
The argument needs no truth predicate for the ambient universe.
If $\lambda<\kappa$ in the binary case, $V_\lambda$ and
$V_\kappa$ still have the same natural numbers and arithmetic
operations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
With each arrow pointing to the theory interpreted, we have
\[
     \FS_i\ \longrightarrow\ \CC_i\
       \longrightarrow\ \PP_i(\kappa)\
       \longrightarrow\ \PP_i(2)\
       \longrightarrow\ \FS_i .
\]
A contradiction translates against the arrows, giving the
equiconsistencies by Lemma~\ref{l:conversion}. For the assertion
about small sentences use the shorter cycle, going directly from
$\PP_i(\kappa)$ to $\FS_i$ by Proposition~\ref{p:shift}. At every
step of this cycle the small membership structures are identified.
\end{proof}

\Needspace{6\baselineskip}
\section{When the term model is a set}\label{sec:set}

The proof translation above uses the answer to one type query at
a time. To prove a consistency sentence inside the constructing
theory we shall obtain the entire sequence of types as a set.
A cofinality bound allows us to choose the next type while leaving
arbitrarily large realizations available.

\Needspace{5\baselineskip}
\begin{lemma}[Types at a strong limit]\label{l:types}
In $\Zm$ let $\mathcal A$ be a well-ordered, Skolemized set
structure in a language of size at most an infinite cardinal $r$.
Suppose $\chi=2^r$ exists. Let $X$ be a linearly ordered subset
of the domain of strong limit cardinality $Q$, where $\cf(Q)>\chi$.
There is a set structure $E\equiv\mathcal A$ generated by order
indiscernibles indexed by $\mathbb Z$, with their shift automorphism.
The type of every finite increasing tuple of generators is realized
on $X$, and the conclusion about names in Lemma~\ref{l:term} holds.
The result also holds in $\Base$ with \textup{(L0)} when the stated
objects exist. In this case $\cf(Q)>\chi$ means that there is no
cofinal set map from $\chi$ to $Q$.
\end{lemma}

\begin{proof}
Color the increasing tuples from $X$ by their complete types in
$\mathcal A$. The formulas with listed variables inject into $r$
by finite string coding, using a pairing on $r$ and a tag for the
length. Thus a single well-ordered space of size $\chi$ suffices for
all the colors.

Call $p_1,\ldots,p_n$ feasible if for every $\xi<Q$ some $H\subseteq X$
admits an injection from $\xi$ and has constant color $p_j$ at each
arity $1\le j\le n$. The empty list is feasible. Suppose the list
through $n$ is feasible and fix an infinite cardinal
$\chi\le\eta<Q$. We can find such an $H$ large enough to apply
Lemma~\ref{l:er} at arity $n+1$, since $\beth_n(\eta)^+<Q$.
On a subset of size at least $\eta$ the next color is constant as
well. We have therefore obtained extensions of arbitrarily large
sizes below $Q$, though the new color may depend on the size.

If no color preserved feasibility, each would have a least bound
$\xi<Q$ witnessing failure. These bounds would be cofinal in $Q$,
contradicting $\cf(Q)>\chi$. Choose the first color preserving
feasibility. Recursion on $\omega$ gives a set of types, coherent
by simultaneous realization of every finite initial list.

In $\Zm$ the definition of feasibility quantifies over individual
sets $H$, so it requires no power set of $X$. In the weak background
we can bound $H$ by $\Pow(X)$ and the injections by $\Pow(Q\times X)$.
Tuple and color tests are bounded in the given tables. Hence bounded
Separation supplies the graph of the least failure bounds, and
bounded recursion with the color space as codomain gives the sequence.
Apply the set construction of Lemma~\ref{l:term}. The generators are
distinct since increasing tuples from $X$ have distinct entries.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Set models of the stratified systems]\label{l:setshift}
Work in $\Zm$. Suppose $\kappa$ is an uncountable regular strong
limit cardinal and the hierarchy through $V_Q$ exists, where
$Q>\kappa$ is a strong limit cardinal. Assume the indicated powers
exist and
\[
     \cf(Q)>2^\nu,\qquad
     \nu=\begin{cases}
            \kappa & i=0,\\
            2^\kappa & i=1.
          \end{cases}
\]
Then $\FS_i$ has a set model satisfying all its axioms uniformly
for internal codes. The same holds in $\Base$ with \textup{(L0)}
under these size hypotheses.
\end{lemma}

\begin{proof}
Equip $V_Q$ with membership, a well-order and a name for $U=V_\kappa$.
For $i=0$ name each element of $U$. For $i=1$ name each subset of
$U$, thus also each element of $U$. These are the two lists of
names needed to pull functions back to $U$ and to represent arbitrary
traces, respectively. By the rank estimate of Lemma~\ref{l:bounded}
the Skolemized language has size at most $\nu$. In $\Zm$ the same
estimate follows by Collection and the given hierarchy. The limit
markers between $\kappa$ and $Q$ constructed in
\secname{sec:reverse} have cardinality $Q$. Apply Lemma~\ref{l:types}
to them. Now $E$, $h$ and the structure $N$ of \eqref{e:newmem}
are sets.

To verify comprehension uniformly, take an internal formula code
and a stratification. Normalize the type of the variable to be
collected to zero. For all indices needed, form the powers of $h$
and $h^{-1}$ by finite composition on the fixed domain. Introduce
variables for the marker levels and translate the atoms as in
Proposition~\ref{p:shift}. Induction on the code using the satisfaction
tables of $N$ and $E$ proves agreement under the shifted assignments.
The invariant ranges over all assignments to the free variables
of the current subformula. A large coordinate $y$ of type $r$ is
replaced by $h^r(y)$, a small coordinate by its name. At quantifiers
use respectively the bijection $h^r:D\to D_r$ and the fact that the
extension of the named $U$ consists exactly of the named elements.
The two tables and finite list of maps suffice for the induction,
with both the formula code and its stratification as variables.

For every realization of the markers in $V_Q$, use its satisfaction
table in the ambient theory to separate the desired subset of the
central level. This is a bounded test with the table as parameter.
The rank of the subset puts it in the next level. The resulting
existential assertion, universally closed over the allowed parameter
tuples, transfers to $E$ by the set of types. This supplies the
comprehension object for every internal code.

For $i=0$ we named only $U$ and its elements. To check small
power sets in this case, transfer the sentence
\[
        \forall a\in U\ \forall b\,(b\subseteq a\longrightarrow b\in U)
\]
from $V_Q$ to $E$. Every such $b$ is therefore one of the named
elements by Lemma~\ref{l:term}, and the shift fixes it. This is all
that the verification of small power sets in
Proposition~\ref{p:shift} requires. Its arguments for the other
single axioms, including Universal Choice, apply unchanged.

For a code defining a partial function on the small domain, restrict
the satisfaction table of $N$ to the names of the inputs and outputs
in $a\times U$, where $a\in U$. The graph is a set. Its range has
ranks bounded below $\kappa$ by regularity, so the image belongs
to $U$. Restricting the same table to a small transitive set containing
a witness verifies the Foundation scheme. For $i=1$ separate the
trace on all of $U$ and use its name. In particular, the set
calculation proves the single sentence
\[
     \forall e\in\omega\
         \bigl(\operatorname{Ax}_{\FS_i}(e)\to\sat(N,e)\bigr).
\]
Induction on the length of a coded proof now gives $\Con(\FS_i)$
in the constructing theory.
\end{proof}

\Needspace{6\baselineskip}
\section{Separating the two systems by cardinal existence}\label{sec:bounds}

How far up the hierarchy can one rule out a moved set? In the graph
interpretation, a moved set gives a descending sequence of ranks.
To contradict Foundation we must collect those ranks. In $\Ss$ we
can do this when each rank has a code in $U$. In $\Sd$ a code may
itself be a subset of $U$. The same two spaces of codes occur in the
opposite direction, where we have to give names to the objects that
the shift must fix.

We use $\Zm$ with Collection and the well-ordering principle
throughout \cite{GHJ}. Recall that $\KK_j$ asks for an uncountable
regular limit cardinal $\kappa$ and the cardinal enumerations through
$\aleph_{\aleph_{\kappa^{+(j+1)}}}$. An enumeration through
$\aleph_\zeta$ is a set function on $\zeta+1$ listing the infinite
initial ordinals in increasing order without omissions. If we have
any strictly increasing sequence of infinite cardinals of length
$\zeta+1$ bounded by $b$, we can recover this enumeration. Separate
the infinite initial ordinals from $b+1$ and enumerate the resulting
well-order up to index $\zeta$. This uses no successor cardinal above
$b$.

\Needspace{6\baselineskip}
\subsection{From fixed ordinals to fixed sets}

Work in $(M,j)$ from Proposition~\ref{g:package}. Cardinalities and
ranks in the lower bound are those of $M$. We distinguish two
assertions about a set $A$. The equality $jA=A$ says that $j$ maps
the members of $A$ onto the members of $A$. Pointwise fixation
requires $jx=x$ for every $x\in A$.

Suppose both assertions hold for an infinite $A$, and put $r=|A|$.
Then $r\le\mu$ by the description of the image of $j$, so
$\Pow(A)$ exists by transport from $\Pow(\mu)$. Every $B\subseteq A$
is fixed, since the members of $jB$ are exactly the $jx$ for
$x\in B$. Applying the same observation once more fixes $\Pow(A)$.
For $U$ we must first justify the size calculation in $M$.
The hierarchy through $\kappa$ is available by
Proposition~\ref{g:package}. Both $U$ and $\kappa$ lie in $j[M]$,
so the product $U\times\kappa$ lies there as well, by transitivity
and the product construction in the image. Hence
$\Pow(U\times\kappa)$ exists in $M$. This is precisely the space
of graphs needed in the last paragraph of Lemma~\ref{l:bounded}.
Together with the power sets below $\kappa$, regularity and the
strong limit property, it gives $|U|=\kappa$ without a general
power set axiom in $M$.

We can therefore use either of the sets
\[
       A_0=U,\qquad A_1=\Pow(U),\qquad
       r_0=\kappa,\qquad r_1=2^\kappa
\]
in this argument, where $r_i=|A_i|$.

Cantor's theorem supplies an upper bound $|\Pow(A)|$ for the search
for $r^+$. Every $\alpha<r^+$ is the order type of a well-order on
a subset of $A$. Its field and relation are fixed, since ordered
pairs of fixed elements are fixed. Applying $j$ to an isomorphism
with $\alpha$ therefore gives an isomorphism of the same order with
$j\alpha$. Transitivity of the image makes this an isomorphism in
$M$. Hence $j\alpha=\alpha$, and the description of the members of
$j(r^+)$ now gives $j(r^+)=r^+$. By Lemma~\ref{g:fixed} the hierarchy
exists through $r^+$, and $jV_\alpha=V_\alpha$ for $\alpha\le r^+$.

Taking $A=A_i$, put
\[
        \xi_i=r_i^+,\qquad X_i=V_{\xi_i},\qquad h_i=|X_i|.
\]
So far we have $jX_i=X_i$ for both $i$, even in the weaker system.
To repeat the argument with $A=X_i$, we need to know what happens
to individual members.

\Needspace{5\baselineskip}
\begin{lemma}\label{k:fixed}
In the interpretation for $\FS_i$, the map $j$ fixes every member
of $X_i$.
\end{lemma}

\begin{proof}
Suppose $y\in X_i$ is moved. Fix a well-order of $X_i$. Given a moved
$x\in X_i$, take the first member of $x\setminus jx$ if possible.
Otherwise take the first member of $jx\setminus x$ and return its
unique preimage in $x$. Both choices are made in $X_i$ by transitivity
and $jX_i=X_i$. Each difference is a set, obtained by pure Separation
with $x$ and $jx$ as parameters. In either case the rule returns a
moved member of $x$.

Starting at $y$, induction on $\omega$ in the expanded language
gives a unique finite history of each length. Write $\alpha_n$ for
the rank at step $n$. We have
\[
              \alpha_{n+1}<\alpha_n<\beta=\rk(y)+1<\xi_i .
\]
These inequalities refer to values given by a formula. Since
$\xi_i=|A_i|^+$, we can fix a set injection $e:\beta\to A_i$.
We shall recover the graph of $n\mapsto\alpha_n$ from a single set.

For $i=0$, apply \textup{(L0)} to the function
$n\mapsto e(\alpha_n)$ on $\omega$. Its graph lies in $U$.
For $i=1$, use \textup{(L1)} to obtain the set
\[
        C=\{\langle n,u\rangle:n\in\omega,\ u\in U,\ u\in e(\alpha_n)\}.
\]
All these pairs belong to $U$. The test for the value $\alpha$ at
$n$ in the second case is
\[
       \forall u\in U\,
       \bigl(\langle n,u\rangle\in C\ \longleftrightarrow\
              u\in e(\alpha)\bigr).
\]
Even an empty row identifies a unique value by injectivity of $e$.
In the first case one simply tests membership of
$\langle n,e(\alpha)\rangle$ in the graph obtained from \textup{(L0)}.
Both tests use only set parameters and pure membership. Separation on
$\omega\times\beta$ gives the ordinal graph, whose range is a nonempty
set of ordinals without a least element.
\end{proof}

\Needspace{6\baselineskip}
\subsection{A set model inside the graph interpretation}

The image of $j$ already has the form of the set model we need.
We verify its axioms uniformly, so that the argument applies even
to a putative proof of contradiction of nonstandard length.

\Needspace{5\baselineskip}
\begin{lemma}\label{k:hered}
In $\Zm$, suppose $s$ is an infinite cardinal and $\Pow(s)$ exists.
Then
\[
           H_{\le s}=\{x:|\tc(\{x\})|\le s\}
\]
is a set. Its membership structure satisfies $\Zm$ for all internal
axiom codes and computes cardinality and regularity of ordinals
through $s$ correctly.
\end{lemma}

\begin{proof}
Since $|s\times s|=s$, we have a set of codes for all relations on
subsets of $s$ with specified field and distinguished point. Keep the
well-founded extensional relations and send each to the image of its
distinguished point under the Mostowski collapse. Well-founded
recursion on a set and the formation of the range use Separation and
Collection. The collapse has transitive range of size at most $s$.
Conversely the membership relation on $\tc(\{x\})$, with $x$ marked,
gives such a code for every $x\in H_{\le s}$.

Put $H=H_{\le s}$. Transitivity gives Extensionality and Foundation.
The size bound gives the empty set, Infinity, Pairing and Union.
For $a\in H$, every subset of $a$ and every well-order of $a$ belong
to $H$. In particular the well-ordering principle holds there.

Work in the ambient theory with the satisfaction table of $H$.
For any formula code and parameter tuple this table selects the
required subset of $a$ for Separation. For Collection, fix a
well-order of $H$ and select the first witness in $H$ for each
input in $a$ having a witness. The range has size at most $s$.
Its transitive closure adds at most $s$ elements for each of at most
$s$ witnesses, by Collection and choice of injections into $s$.
Thus the range belongs to $H$. The same argument works with the
code as a variable. The substitution law for the table, proved
by induction on internal formula depth, identifies these tests
with satisfaction of the corresponding coded scheme instances.
Finally, all relations between ordinals at most
$s$ belong to $H$, including the maps testing equinumerosity and
cofinality.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{k:lower}
For $i=0,1$ we have $\FS_i\vdash\Con(\KK_i)$.
\end{proposition}

\begin{proof}
For an uncountable initial ordinal $\zeta$ with a hierarchy through
$\zeta$, the sequence
\[
                  \eta\longmapsto |V_{\omega+\eta}|
                    \qquad (\eta\le\zeta)
\]
is strictly increasing by Cantor's theorem. It ends at $|V_\zeta|$
because $\omega+\zeta=\zeta$. Thus $\aleph_\zeta$ exists and
$\aleph_\zeta\le |V_\zeta|$.

Use this estimate first at $\zeta=\xi_i$, obtaining
$\aleph_{\xi_i}\le h_i$. By Lemma~\ref{k:fixed} we can apply the
fixed-order argument to $A=X_i$. In particular all ordinals through
$h_i$ are fixed, so $V_{h_i}$ exists and is fixed as a set. Its
cardinality is at most $\mu$ since it belongs to the image of $j$.
The second application, at $\zeta=h_i$, gives
\[
        \aleph_{\aleph_{\kappa^{+(i+1)}}}
        \ \le\ \aleph_{\aleph_{\xi_i}}
        \ \le\ \aleph_{h_i}
        \ \le\ |V_{h_i}|\ \le\ \mu .
\]
Here $\xi_0=\kappa^+$ and $\xi_1=(2^\kappa)^+\ge\kappa^{++}$.

Apply Lemma~\ref{k:hered} in $M$ at $s=\mu$. The enumeration graphs
and the finite succession of cardinals above $\kappa$ have hereditary
size at most $\mu$. They remain correct in $H_{\le\mu}^M$, as does
the assertion that $\kappa$ is an uncountable regular limit cardinal.
This proves that the set structure satisfies $\KK_i$ uniformly.
Soundness in $M$ gives its consistency, and Proposition~\ref{g:package}
identifies this arithmetic assertion with the one in $\FS_i$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Power sets in the constructible hierarchy}

For the converse we need a strong limit $Q$ with enough cofinality
to choose the types in Lemma~\ref{l:types}, and a set $V_Q$ on which
to evaluate them. The cardinal axiom of $\KK_j$ supplies no power
sets explicitly. We show that in $L$ the existence of $\beta^+$
ensures the existence of $\Pow(\beta)$.

\Needspace{5\baselineskip}
\begin{lemma}\label{k:inner}
In $\Zm$ the constructible class $L$ satisfies $\Zm$ and $V=L$,
scheme by scheme. It has the ambient ordinals and arithmetic.
\end{lemma}

\begin{proof}
For each set $a$ one can form $\operatorname{Def}(a)$ by taking the
range of the operation sending a formula and a finite tuple of
parameters to the subset of $a$ they define over $(a,\in)$. The tuple
sets and the satisfaction table exist by set recursion and Collection.
Thus the recursion starting with the empty set, applying
$\operatorname{Def}$ at successors (with
$\operatorname{Def}(\varnothing)=\{\varnothing\}$) and taking unions at limits,
exists through every ordinal. Induction gives the increasing
transitive levels $L_\alpha$ with $L_\alpha\cap\Ord=\alpha$.

To verify Separation in $L$, fix a finite list of formulas closed
under subformulas. Above any given level $L_\gamma$ we can find a
larger level containing witnesses for all existential formulas on
the list with parameters in $L_\gamma$ that have witnesses in $L$.
Indeed, the tests are fixed formulas relativized to $L$. Collection
bounds the least level indices of witnesses simultaneously. Iterate
the operation of taking the least such larger index through $\omega$.
At the supremum $\eta$, induction on the list gives agreement of
$L_\eta$ with $L$ for all parameters in $L_\eta$. Starting above
the domain and parameters of the desired instance of Separation,
we obtain its subset in $L_{\eta+1}$.

For Collection in $L$, the same ambient bound on indices gives a
single $L_\gamma$ containing witnesses for the entire domain, and
$L_\gamma\in L_{\gamma+1}$. Pairing and Union follow by definability
over transitive levels, and the construction gives Infinity,
Extensionality and Foundation. These arguments allow the level
recursion inside $L$ before we have verified choice there. The
recursion yields the original levels, since $L$ has the same finite
tuples of its elements and the same satisfaction relation on each
of its set structures, by induction on formulas. This proves $V=L$
inside $L$. Internally well-order the levels by retaining the previous
order and appending new elements in order of their least definitions,
using formula numbers and the previous order on finite parameter
tuples, with length compared first. The resulting orders restrict
to well-orders of all sets in $L$. The finite ordinals and the
recursions defining arithmetic agree by transitivity.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{k:gch}
In $\Zm+(V=L)$, if an infinite cardinal $\beta$ has a successor
cardinal, then $\Pow(\beta)$ exists and $2^\beta=\beta^+$.
\end{lemma}

\begin{proof}
Fix $x\subseteq\beta$. We will show $x\in L_{\beta^+}$ by collapsing
a hull that remembers how the earlier levels were formed. Take a
limit $\eta>\beta$ with $x\in L_\eta$. Expand $(L_\eta,\in)$ by
the predicates
\[
 \begin{aligned}
   R(\gamma,y)&\ \longleftrightarrow\ y\in L_\gamma,\\
   S(\gamma,e,t)&\ \longleftrightarrow\
                       (L_\gamma,\in)\models\varphi_e[t]
 \end{aligned}
\]
for $\gamma<\eta$, using the second predicate for nonempty levels
and valid formula and assignment codes. Include a predicate for
legality of a formula code and a parameter list over the indicated
level with one position left free. These predicates are sets
in the ambient theory by Collection. Finite tuples of elements of
$L_\eta$ belong to $L_\eta$ since $\eta$ is a limit.

Take an elementary substructure with domain $B$ containing
$\beta\cup\{\beta,x\}$ and of size $\beta$. For this, well-order
$L_\eta$ and close the given set under first witnesses for formulas
of the expanded structure. Each step uses the satisfaction table
of that structure and has size at most $\beta$, as does the union
after $\omega$ steps. The union satisfies the existential witness
criterion. In particular $B$ contains all natural numbers and is
closed under finite tuples. In fact, induction on the length gives
both directions. Appending an entry preserves membership in $B$,
and evaluation at each natural number in the domain of a tuple in
$B$ gives an element of $B$. This applies to all internal lengths.
For every nonzero $\gamma\in B\cap\eta$,
\[
                    B\cap L_\gamma\prec L_\gamma.
\]
To see the uniformity here, write $t[z]$ for the assignment obtained
by inserting $z$ in the designated position of a finite assignment
$t$. Existence of a witness in $L_\gamma$ is expressed by
\[
            \exists z\,\bigl(R(\gamma,z)\land S(\gamma,e,t[z])\bigr).
\]
Assignment update is a definable operation on finite graphs.
Elementarity gives a witness in $B$
for this single formula with $e,t\in B$. Induction on formula codes
now gives the displayed elementarity for every internal formula.

Let $\pi$ be the transitive collapse of $(B,\in)$, and let $\rho$
be the order type of $B\cap\eta$. We claim
\[
                 \pi''(B\cap L_\gamma)=L_{\pi(\gamma)}
                     \qquad(\gamma\in B\cap\eta).
\]
Induct in the order on $B\cap\eta$. The first two levels are immediate.
At $\gamma=\delta+1$ with $\delta>0$, each $y\in B\cap L_{\delta+1}$
has a definition over $L_\delta$. Its code $e$ and parameter tuple
$t$ may be taken in $B$, since the condition on a legal pair is
\[
   \forall z\,
   \bigl(z\in y\ \longleftrightarrow\
                   (R(\delta,z)\land S(\delta,e,t[z]))\bigr).
\]
Here legality requires the parameters to be in $L_\delta$, even
when $y$ is empty. On $B\cap L_\delta$ this definition agrees with
the one over $L_\delta$ by the preceding argument.
Transporting it by the induction isomorphism puts $\pi(y)$ in
$\operatorname{Def}(L_{\pi(\delta)})$. Conversely each definition
over $L_{\pi(\delta)}$ pulls back to a code and parameter tuple in
$B$. The subset it defines over $L_\delta$ lies in $B$ by uniqueness
and elementarity, and collapses to the required subset. At a limit
$\gamma$, any $y\in B\cap L_\gamma$ lies in some $L_\delta$ with
$\delta\in B\cap\gamma$, by elementarity using $R$. Taking unions
proves the claim.

The same union argument at $\eta$ identifies the collapse with
$L_\rho$. Since $\beta\subseteq B$, the collapse fixes each ordinal
below $\beta$ and hence fixes $x$. We have $|\rho|\le\beta$, so
$x\in L_\rho\subseteq L_{\beta^+}$.

Finally $|L_\gamma|\le\max(\aleph_0,|\gamma|)$ by counting definitions
at successors and taking unions at limits. Collection and choice
supply the simultaneous injections needed at a limit. Separating the
subsets of $\beta$ from $L_{\beta^+}$ gives $\Pow(\beta)$ and the
bound $2^\beta\le\beta^+$. Cantor's theorem gives equality.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{k:local}
In $\KK_j$, $0\le j\le2$, let $\kappa$ witness the cardinal axiom
and put
\[
    \tau=\kappa^{+(j+1)},\qquad \theta=\aleph_{\aleph_\tau},
    \qquad \tau'=(\kappa^{+(j+1)})^L,\qquad
    \Theta=(\aleph_{\tau'})^L .
\]
In $L$, the cardinal $\kappa$ is strongly inaccessible, and power
sets and GCH hold at every infinite cardinal below $\theta$.
Moreover $L$ has the hierarchy through $V_\Theta^L$, and in $L$
the cardinal $\Theta$ is strong limit of cofinality $\tau'$.
\end{lemma}

\begin{proof}
By Lemma~\ref{k:inner} we may use $\Zm$ in $L$. Every ambient
cardinal remains a cardinal there. Thus $\kappa$ is still a limit
cardinal, and it stays regular since a cofinal map in $L$ would
also be cofinal in the ambient universe. Each infinite $L$-cardinal
below $\theta$ has a successor in $L$ by search up to $\theta$.
Lemma~\ref{k:gch} gives the asserted power sets and GCH, hence the
strong limit property of $\kappa$ in $L$.

Enumerate the infinite $L$-cardinals in $\theta+1$ inside $L$.
Viewed from the ambient universe, this list includes all ambient
infinite cardinals through $\theta$. Its order type is therefore
at least $\aleph_\tau+1$, so the indices used below are available.
Comparing successors above
$\kappa$ and then the values at the two indices gives
\[
       \tau'\le\tau,\qquad
       \Theta\le\aleph_\tau<\theta,\qquad
       (\aleph_\Theta)^L\le\theta .
\]
For the strict inequality, $\tau$ is a successor cardinal whereas
$\aleph_\tau\ge\tau$ is a limit cardinal. Thus
$\aleph_\tau>\tau$ and $\aleph_{\aleph_\tau}>\aleph_\tau$.

Work now in $L$. Induction through $\Theta$ constructs the hierarchy
with $|V_\alpha|\le\aleph_\alpha$ for $\alpha\le\Theta$. For
$\alpha<\Theta$ the bound is strictly below $\theta$, so we can
transport a power set to $V_\alpha$ and apply GCH. At a limit use
Collection to assemble the unique earlier hierarchies and bound
the size of their union. This last step suffices at $\Theta$ itself.
The successor cardinal $\tau'$ is regular by Collection and choice.
The strictly increasing continuous enumeration of the alephs up to
index $\tau'$ therefore gives $\cf(\Theta)=\tau'$. GCH below
$\Theta$ makes this limit cardinal strong limit.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Counting the names}

\Needspace{5\baselineskip}
\begin{proposition}\label{k:upper}
For $i=0,1$ we have $\KK_{i+1}\vdash\Con(\FS_i)$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{k:local} with $j=i+1$ and work in $L$. For $\Ss$
the names for the elements of $U$ require $\nu=\kappa$ symbols.
For $\Sd$ we name the elements of $\Pow(U)$, so $\nu=2^\kappa$.
The number of possible types at a fixed arity is at most $2^\nu$.
Local GCH gives in the two cases, respectively,
\[
       (2^\nu)^+=\kappa^{++}
       \qquad\text{and}\qquad
       (2^\nu)^+=\kappa^{+++}.
\]
Thus $\cf(\Theta)=\tau'=(2^\nu)^+$ in either case. We have the
hierarchy through $V_\Theta$ and all the power sets required below
$\Theta$. Lemma~\ref{l:setshift} with $Q=\Theta$ gives a set model
satisfying all internal axiom codes of $\FS_i$. The proof in $L$
of the single sentence $\Con(\FS_i)$ uses only finitely many scheme
instances. Lemma~\ref{k:inner} supplies them and transfers the
arithmetic conclusion to the ambient theory.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:mainbounds}]
Propositions~\ref{k:lower} and~\ref{k:upper} give the first four
comparisons. In $\Z+I$ choose a strongly inaccessible $\kappa$ and
take $s=\aleph_{\aleph_{\kappa^{+3}}}$. Lemma~\ref{k:hered} gives a
set model of $\KK_2$, since the required enumerations again have
hereditary size at most $s$.

For each adjacent pair $A,B$ the fixed $B$-proof of $\Con(A)$
gives
\[
              \pa\vdash\Con(B)\longrightarrow\Con(A).
\]
To see this, fix the arithmetic interpretation in $B$. The theory
$\pa$ verifies the finitely many $B$-proofs of the interpreted
axioms of Robinson arithmetic. Formalized $\Sigma^0_1$ completeness
then converts a contradiction in $A$ into a $B$-proof of
$\neg\Con(A)$, which can be combined with the fixed proof. In $\Sd$ we have
$\Con(\KK_1)$, so the implication for $A=\Ss$, $B=\KK_1$ yields
$\Con(\Ss)$. A reverse implication provable in $\pa$ would allow
$B$ to infer its own consistency from $\Con(A)$, contrary to the
second incompleteness theorem if $B$ is consistent.
\end{proof}

\Needspace{6\baselineskip}
\section{Which rank cuts reflect prenex formulas?}\label{sec:cut}

The rank cut in Section~\ref{sec:graph} omits some order types.
Nevertheless it reflects a substantial class of sentences. We first
identify the feature of the cut that gives reflection. We then build
a second cut with that same feature in a much weaker theory. This will
measure how much of the partition principle reflection alone can
recover.

Write $(*)$ for the scheme with instances
\begin{equation*}\label{c:prenex}
\begin{split}
 &\forall\vec x\,\exists\vec y\,\psi(\vec x,\vec y,\vec p)
       \ \longrightarrow\\
 &\quad\forall b\in\Ord\ \exists\lambda\in\Ord\
  \bigl[b<\lambda\land\vec p\in V_\lambda
       \land\forall\vec x\in V_\lambda\,\exists\vec y\in V_\lambda\,
                         \psi(\vec x,\vec y,\vec p)\bigr],
\end{split}
\tag{$*$}
\end{equation*}
universally closed in the parameters. The matrix $\psi$ is bounded.
Both unbounded blocks of the antecedent precede the entire matrix.
A restriction on a tuple applies to each entry, and $\kappa$ is
included among the parameters. Put
\[
 B_i=\Base+\Rdef(\theta_i),\qquad
 R_i=B_i+(*),\qquad R_\cup=R_0\cup R_1.
\]
By Lemma~\ref{l:local} the stronger local scheme implies the weaker
one. Writing the union keeps track of the two schemes verified in
the same model.

\Needspace{5\baselineskip}
\begin{theorem}\label{c:weak}
The theory $\KK_0$ proves that $R_\cup$ has a set model whose
arithmetic is isomorphic to its own. In particular,
$\KK_0\vdash\Con(R_\cup)$.
\end{theorem}

\Needspace{6\baselineskip}
\subsection{Bounding witnesses without a predicate for the cut}

Consider a membership structure $N$ with a hierarchy through
$X=V_\delta^N$ for a limit ordinal $\delta$ of $N$. We read its
sets by their extensions. Let $J$ be a nonempty initial segment
of the ordinals below $\delta$, closed under successor, and put
$W=\bigcup_{\alpha\in J}V_\alpha^N$. All order comparisons in this
construction are those of $N$. We need the following property.
\begin{equation}\label{c:sup}
 \text{If $B$ is a set of ordinals in $N$ and every member lies in
 $J$, then }\sup{}^N B\in J.
\end{equation}
In both applications $N$ can be ill-founded from outside.
The operations described as internal below take place in $N$.
We check their existence separately in the two cases.

Suppose the antecedent of \eqref{c:prenex} holds in $W$ at
$\vec p$. For $\vec x$ from $X$ search in $N$ for the least
$\eta<\delta$ with
\[
          \exists\vec y\in V_\eta^N\quad
                   X\models\psi(\vec x,\vec y,\vec p).
\]
Call the result $g(\vec x)$ and give it value zero on failure.
For tuples from $W$ the search succeeds with value in $J$. Indeed
the finitely many witnesses belong to a common level of the cut,
and bounded truth is absolute between $W$ and $X$. Now form
internally
\begin{equation}\label{e:witness-step}
 F(\alpha)=
   \max\bigl\{\alpha,\ \sup{}^N\{g(\vec x):\vec x\in V_\alpha^N\}\bigr\}+1
                     \qquad(\alpha<\delta),
\end{equation}
using zero as default if the result reaches $\delta$.
By \eqref{c:sup}, for $\alpha\in J$ the value belongs to $J$ and
exceeds $\alpha$.

Start at $\alpha_0\in J$ above the prescribed bound with
$\vec p\in V_{\alpha_0}^N$. Take an internal iteration
$\alpha_{n+1}=F(\alpha_n)$ through $\omega^N$. Suppose we can use
induction with the predicate for $J$ on these indices. Every term
then belongs to $J$, so the supremum $\lambda$ of the internal
range belongs to $J$ by \eqref{c:sup}. The limit clause gives
\[
                   V_\lambda^N=\bigcup_{n\in\omega^N}V_{\alpha_n}^N.
\]
Each finite tuple from this level occurs at some stage. Its witnesses
occur by the next stage, so bounded absoluteness gives the consequent
of \eqref{c:prenex}. The search and the iteration use $X$, the
parameters and the formula. The cut occurs only in the argument
that the bounds stay inside it.

\Needspace{5\baselineskip}
\begin{proposition}\label{p:plus}
Adding $(*)$ to any one of $\CC_i$, $\PP_i(\kappa)$ and $\PP_i(2)$
preserves its equiconsistency with $\FS_i$.
\end{proposition}

\begin{proof}
Take $N=M$ from Proposition~\ref{g:package}, $\delta=d+\omega$ with
$d$ as in Lemma~\ref{g:fixed}, and $W$ as in \eqref{g:W}. Its ordinal
segment $J$ is bounded by $\gamma_0^+<d$. The complement of $J$ in
the ordinals of $M$ has no first member. Otherwise, for that first
ordinal $\zeta$, successor closure would make $\zeta$ a limit
and $W$ would be the set $V_\zeta^M$ in $M$.
The fixed assertion \eqref{e:A} would then hold in this set structure
by Proposition~\ref{g:cut}. Starting at zero, choose the least
witness $\gamma$ in the structure and pass to the ordinal of the
successful sum. The next witness must be strictly smaller, since
otherwise restriction would give the forbidden sum. Each choice is
now definable in pure membership from $V_\zeta^M$ and $\kappa$. Recursion on
$\omega$ in $M$ would collect the decreasing ordinals, contradicting
Foundation.

If the internal supremum of a set of ordinals from $J$ lay outside
$J$, a smaller ordinal outside $J$ would still bound the set.
This proves \eqref{c:sup}. For each fixed bounded matrix, pure
Separation and Collection in $M$ provide $g$, $F$, their required
ranges and the iteration. Induction on $\omega$ for the expanded
language applies to the formula defining $J$. Thus the argument
above proves $(*)$ in $W$ instance by instance.

The derivation depends effectively on the matrix, by substitution
and the induction for bounded absoluteness. The verification in
$\pa$ is as in Lemma~\ref{l:conversion}. We have interpreted
$\CC_i+(*)$ in $\FS_i$. Proposition~\ref{p:tree} gives both partition
sentences there, and the interpretations back to $\FS_i$ use no
new scheme.
\end{proof}

\Needspace{6\baselineskip}
\subsection{A model using generators of low rank}

For Theorem~\ref{c:weak} we need the same proof of reflection for
\emph{all} formula codes at once. The set construction of
Lemma~\ref{l:types} supplies an automorphism. Its generators need
not be ordinals. A moved object has a moved member, so a generator
in $V_\delta$ already gives a descent of ranks below $\delta$.
This lets us use $|V_\delta|$ possible generators even when the
number of available ordinals is only $\delta$.

Let $\mathsf H$ be $\Zm$ with a designated uncountable regular
strong limit cardinal $\kappa$ and the power sets, successor cardinal and hierarchy in the display
\begin{equation}\label{c:height}
     r=2^\kappa,\qquad \chi=2^r,\qquad
     \delta=\chi^+,\qquad V_{\delta+\omega}.
\end{equation}
In \eqref{c:height} we require the function giving all levels through the last one.

\Needspace{5\baselineskip}
\begin{lemma}\label{c:h}
In $\mathsf H$ there is a set structure $W$ with the same arithmetic
as the ambient universe and
\[
       \forall e\in\omega\
          \bigl(\operatorname{Ax}_{R_\cup}(e)\to\sat(W,e)\bigr).
\]
\end{lemma}

\begin{proof}
Work in $\mathsf H$. Here and below \emph{external} means external to
the auxiliary set structure $\mathcal N$ that we construct. Thus
external finite lengths range over the entire $\omega$ of $\mathsf H$.

\smallskip
\noindent\emph{The fixed initial segment.}
Put $\theta=\kappa^+$, $X=V_\delta$ and $Q=|X|$.
The strictly increasing cardinals $|V_\alpha|$ for $\alpha<\delta$
have supremum at least $\delta$. Taking the union of the levels
shows that this supremum is $Q$. Each cardinal below $Q$ embeds
in a level whose power set is still smaller than $Q$. Thus $Q$ is
strong limit, and regularity of $\delta$ gives $\cf(Q)=\delta>\chi$.

Expand $(V_{\delta+\omega},\in)$ by a well-order and names for
$\omega,\kappa,\theta,\delta,X$, every ordinal $\xi\le\theta$ and
every relation
\[
                p\subseteq\beta^m\qquad(\beta<\theta,\ m<\omega).
\]
Also name the hierarchy $H_\delta$ through $\delta$ and the
satisfaction table $T_X$ for $(X,\in)$, whose rank we check below.
There are at most $r$ names. Indeed $|\beta|\le\kappa$, each space
of relations has size at most $2^\kappa$, and $\theta\le r$.
Skolemize to obtain $\mathcal A$. Apply Lemma~\ref{l:types} with
$X$ ordered by the chosen well-order. We obtain a set structure
$\mathcal N\equiv\mathcal A$ with domain $N$, distinct generators
$z_i\in^{\mathcal N}X^{\mathcal N}$ for $i\in\mathbb Z$ and the
automorphism $h(z_i)=z_{i+1}$.

Write $[u]_N=\{v\in N:v\in^{\mathcal N}u\}$ and use superscript
$N$ for internal values. The symbol $<_N$ denotes internal ordinal
order. By the assertion about names in
Lemma~\ref{l:term}, applied also to the definable successor of
$\theta$, we have
\begin{equation}\label{c:agree}
      ([(\theta+1)^N]_N,<_N)\cong(\theta+1,<),\qquad
                  [\omega^N]_N\cong\omega .
\end{equation}
Identify these ordinals. The arithmetic operations agree by their
recursion equations. By induction on length, starting with the empty
list and appending one entry at a time, each external finite list of
elements of $[X^N]_N$ has an internal code. Conversely we can read
each entry of an internal list by \eqref{c:agree}. In particular,
each named relation on $\beta^m$ has exactly its prescribed tuples.

\smallskip
\noindent\emph{The cut.}
Every moved $a$ has a moved member. Otherwise surjectivity
gives $[h(a)]_N=h''[a]_N=[a]_N$, contrary to extensionality.
Starting at $a_0=z_0$, use an external well-order of $N$ to select
the first moved member $a_{n+1}$ of $a_n$. Their internal ranks
satisfy
\[
          d_{n+1}<_N d_n<_N\delta^N,\qquad d_n=\rk^N(a_n).
\]
Every $d_n$ is above $\theta^N$, since otherwise a tail would
descend in the well-order of \eqref{c:agree}. Put
\[
 \begin{aligned}
   J&=\{\alpha\in[\delta^N]_N:\forall n\in\omega\ \alpha<_N d_n\},\\
   D&=[X^N]_N,\qquad D_\alpha=[V_\alpha^N]_N,\qquad
   W=\bigcup_{\alpha\in J} D_\alpha .
 \end{aligned}
\]
Equip $W$ with the inherited membership and $\kappa^N$.
The cut contains $\theta^N$ and is closed under successor, since
$\alpha<_N d_{n+1}$ implies $\alpha+1\le_N d_{n+1}<_N d_n$.
For any internal set $B$ of ordinals with $[B]_N\subseteq J$ we have
$\sup{}^N B\le_N d_{n+1}<_N d_n$ for each $n$. This proves
\eqref{c:sup}. Only the ambient construction has used the sequence
of the $d_n$.

\smallskip
\noindent\emph{Truth on the levels.}
Each $D_\alpha$, $W$ and $D$ is transitive relative to
$\in^{\mathcal N}$, and every internal subset of an element of $W$
belongs to $W$ by rank. All entries of a finite tuple from $W$ lie in a common level.
Induct externally on the length, taking the larger of two bounds
at each step.
Above $\theta^N$ the code for the tuple as a function graph requires
only a fixed finite number of additional levels. Hence the code
also belongs to $W$.

The membership structure on $X$ has a satisfaction table in
$V_{\delta+\omega}$. Construct it in $\mathsf H$ by
Lemma~\ref{l:tables}. Each finite assignment is in $X$, since
$\delta$ is a limit and the assignment is a single graph.
The space of assignments, the table and the relations checking
its recursion have ranks below $\delta$ plus a fixed finite
number. The assertion that the table satisfies the clauses for
every code is first-order in $\mathcal A$ and transfers to
$\mathcal N$. Read externally, the transferred table agrees with
truth on $D$ for every code of $\mathsf H$. Indeed, induct on
formulas in $\mathsf H$. The assignments correspond by
\eqref{c:agree}, and at an existential step the external extension
of the internal domain is exactly $D$. For bounded formulas the
same induction gives absoluteness between $D_\alpha$, $W$ and $D$
on common arguments, since every member of a bound already belongs
to the smaller domain.

\smallskip
\noindent\emph{The background axioms.}
The ordinals of $W$ are exactly $J$, by the bounded test for
ordinalhood and the internal rank of an ordinal. For $\alpha\in J$
the hierarchy function through $\alpha$ has rank at most $\alpha$
plus a fixed finite number and belongs to $W$. Its power set
steps are correct by subset closure, and its levels, as $\alpha$
varies, exhaust $W$. The same rank estimates give transitive
containment, Pairing, Union, Power Set and well-orders.
Extensionality and set Foundation descend by transitivity, and
$\omega^N$ witnesses Infinity. In $\mathcal A$, for every bounded
formula code, assignment and set in $X$, the subset selected by
the table on $X$ exists in $X$. Transfer and bounded absoluteness
give bounded Separation in $W$ uniformly. Finally the sets
and maps testing the properties of $\kappa$ and the assertion
$\theta=\kappa^+$ lie within finitely many levels above $\theta$.
These assertions hold in $\mathcal A$, transfer to $\mathcal N$
and hold in $W$.

\smallskip
\noindent\emph{Prenex reflection.}
Use the calculation of \eqref{e:witness-step} with $D$ in the role
of the external extension of the search domain. We verify that
one assertion in $\mathcal A$. For each bounded matrix code,
each admissible pair of block lengths, each parameter assignment
in $X$ and each $\alpha_0<\delta$, there are tables for $g$ and
the ranges $g''(V_\alpha^{\,m})$ for $\alpha<\delta$, where $m$
is the length of the first block. There are also $F$ as in
\eqref{e:witness-step}, a function $u$ on $\omega$ and an ordinal
$\lambda$ satisfying
\[
 u(0)=\alpha_0,\qquad u(n+1)=F(u(n)),\qquad
 \lambda=\sup\operatorname{ran}(u).
\]
The assertion includes the defining clauses. For $g$ it tests
existence at the proposed level, failure at each smaller level
and the zero convention if every level fails. It reads the levels
from $H_\delta$ and the matrix from $T_X$. It also checks the exact
ranges and the default in the definition of $F$.

In $\mathsf H$ we obtain these tables by Separation, Collection
and recursion. Each tuple is a single graph in $X$, irrespective
of block length. Coding the tables by relations on such tuples
and ordinals at most $\delta$ costs only a fixed finite number of
levels above $\delta$. Hence the assertion holds in $\mathcal A$
and transfers to $\mathcal N$ with all its correctness clauses.
By \eqref{c:agree} the verification of truth on $D$ covers the
transferred codes, and induction in $\mathsf H$ on the iteration
covers every internal index. The calculation using \eqref{c:sup}
now proves $(*)$ for every code.

\smallskip
\noindent\emph{The local schemes.}
Take $\tau=\kappa$ or $\theta$. Given an instance of \eqref{e:rp}
in $W$, use the satisfaction table of the set structure $W$ in
$\mathsf H$ to form the actual relations
\[
       P_j=\{\vec u\in\tau^{m_j}:
                   W\models\varphi_j(\vec u,\vec a_j)\}.
\]
Close the prescribed list $\Phi$ under subformulas. Choose least
witnesses for its existential subformulas in $(\tau,<,\vec P)$,
using zero as default. Starting above any given $\xi<\tau$, take
successive strict bounds on the preceding bound and the outputs
on tuples below it. Regularity of $\tau$ in $\mathsf H$ keeps
the supremum $\beta$ of these $\omega$ bounds below $\tau$.
The witness criterion gives agreement on $\Phi$ at $\beta$.

Here we use the names for relations. Even though the definitions
of $P_j$ refer to $W$, the restrictions $P_j\cap\beta^{m_j}$
are among the relations named in $\mathcal A$, since $\beta<\theta$.
Their interpretations belong to $W$ by rank and have exactly
the right tuples by \eqref{c:agree}. Their finite list has a code
in $W$. Induction over the given formulas, with the predicates
replaced by their definitions, proves the instance there.
This verifies both schemes for all codes of $\mathsf H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:weak}]
Pass to $L$ in $\KK_0$ by Lemma~\ref{k:local}. In $L$ the cardinal
$\kappa$ is strongly inaccessible and the hierarchy exists through
$\Theta=\aleph_{\kappa^+}$. Local GCH gives
\[
         r=\kappa^+,\qquad \chi=\kappa^{++},\qquad
         \delta=\kappa^{+++},\qquad \delta+\omega<\Theta .
\]
Thus $L$ satisfies the hypotheses of Lemma~\ref{c:h}. Its resulting
set model still satisfies the asserted sentence in the ambient
theory, since $L$ has the same arithmetic and the same finite
assignments on that structure. Induction on codes transfers its
satisfaction table. Formalized soundness gives the conclusion.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}\label{c:obstruction}
If $\KK_0$ is consistent, then so is
\[
 R_\cup+\Con(R_\cup)+\neg\Con(\KK_0)
                    +\neg\Con(\Ss)+\neg\Con(\Sd).
\]
Under this assumption $\pa$ proves neither
$\Con(R_i)\to\Con(\FS_i)$ nor $\Con(R_\cup)\to\Con(\FS_i)$
for $i=0,1$.
\end{corollary}

\begin{proof}
By the second incompleteness theorem take a model of
$\KK_0+\neg\Con(\KK_0)$. Apply Theorem~\ref{c:weak} inside it.
Read the resulting set structure externally, using the membership
relation given by the model. The internal satisfaction test agrees
with external satisfaction for each standard formula by induction
on its formation. Thus the structure satisfies $R_\cup$. Its
arithmetic is the original model's arithmetic, which satisfies
$\Con(R_\cup)$ and $\neg\Con(\KK_0)$. Theorem~\ref{k:chain}
and its proof give both implications
$\Con(\FS_i)\to\Con(\KK_0)$ in $\pa$. Hence the displayed theory
holds in this structure. Its arithmetic also satisfies $\pa$ and
both $\Con(R_i)$, giving the last assertion.
\end{proof}

\Needspace{6\baselineskip}
\section{When a definable trace must be a set}\label{sec:limits}

In the proof of \eqref{c:prenex}, each input already had a witness
in the cut. This allowed us to search in a larger domain without
changing the truth of the bounded matrix. A bounded quantifier
\emph{before} the search can pose another question. Do all the
inputs that have witnesses form a set?

\Needspace{6\baselineskip}
\subsection{A single test for order types}

By full one-way $\Pi_2$ reflection we mean the following scheme.
Each true $\Pi_2$ formula with set parameters holds in some transitive
set containing the parameters as elements. We use the L\'evy class
closed under finite conjunction, disjunction and bounded
quantification, so in particular we allow bounded quantifications of
a disjunction of a $\Pi_1$ and a $\Sigma_1$ formula. Reflection to
a rank level implies the stated transitive-set version.

\Needspace{5\baselineskip}
\begin{lemma}\label{l:collection}
Over either $B_i$, strict prenex reflection $(*)$ implies
$\Delta_0$-Collection. Full one-way $\Pi_2$ reflection implies both
$\Delta_0$-Collection and Separation for predicates
$\exists u\,\varphi_0(x,u,p)$ with $\varphi_0$ bounded.
\end{lemma}

\begin{proof}
Given witnesses on $a$, reflect the true formula
\[
         \forall x\,\exists y\
               (x\notin a\lor\varphi_0(x,y,p))
\]
with $a$ among the parameters. Every $x\in a$ belongs to the
reflecting set by transitivity. That set therefore collects witnesses
by bounded absoluteness. Both versions of reflection suffice.

For Separation put $b=\Pow(a)$. If the trace of the existential
predicate on $a$ were missing, every candidate $z\in b$ would give
a wrong answer at some $x\in a$. In symbols,
\begin{equation}\label{e:disagree}
\begin{split}
 \forall z\in b\ \exists x\in a\ \bigl[
     &(x\in z\land\forall v\,\neg\varphi_0(x,v,p))\\
     {}\lor{}&(x\notin z\land\exists u\,\varphi_0(x,u,p))\bigr].
\end{split}
\end{equation}
The disjunction belongs to the stipulated class. In fact the two
cases are decided by $x\in z$, so inside the bounded quantifiers we
could equally write $\forall v\,\exists u$ followed by the
disjunction with both unbounded quantifiers removed. Reflect
\eqref{e:disagree} to a transitive set $t$ containing $a,b,p$. By bounded Separation in the
ambient universe we may form
\[
           z_*=\{x\in a:\exists u\in t\ \varphi_0(x,u,p)\}.
\]
Since $z_*\in b\subseteq t$, the reflected assertion applies to $z_*$.
Bounded absoluteness says that $z_*$ gives exactly the answers of
$t$ on $a$, a contradiction. Including the entire power set $b$
as a parameter ensures that $t$ sees this particular candidate.
\end{proof}

For a set well-order $(X,R)$ let $X_{<x}=\{y\in X:yRx\}$. Let
\eqref{e:seg} denote the single Separation assertion that for every
such order there is a set
\begin{equation*}\label{e:seg}
  D_R=\{x\in X:(X_{<x},R\!\upharpoonright X_{<x})
                         \text{ has an ordinal type}\}.
  \tag{S}
\end{equation*}
An ordinal together with an isomorphism gives one existential
certificate. The test for ordinalhood is bounded under set Foundation.
The domain, range, injectivity and order tests are bounded in
$X,R$ and the certificate. Thus \eqref{e:seg} uses just one strict
$\Sigma_1$ predicate with parameters.

\Needspace{5\baselineskip}
\begin{lemma}\label{l:collapse}
Over $B_i$ with $\Delta_0$-Collection, \eqref{e:seg} is equivalent
to the assertion that every set well-order has an ordinal type.
\end{lemma}

\begin{proof}
An ordinal type for the whole order gives one for every initial
segment by restriction, so $D_R=X$. Conversely suppose $D_R$ is
a set. If it misses a point, let $a$ be the first point missed.
Use $\Delta_0$-Collection on $X_{<a}$ to obtain a set $C$
of certificates $\langle\xi,h\rangle$, with $h$ an isomorphism
onto $\xi$. For each $xRa$ the ordinal $\xi_x$ for the segment
below $x$ is unique. Separate its graph in
$X_{<a}\times\bigcup\bigcup C$ by requiring some member of $C$
to certify the pair. This bounded test discards any irrelevant
elements of the collecting set.

For $yRx$ the isomorphism at $x$ sends $y$ to $\xi_y$, by restriction
and uniqueness. Thus $x\mapsto\xi_x$ is increasing and every ordinal
below one of its values is also a value. Its range is an ordinal,
giving the missing isomorphism at $a$. Hence $D_R=X$. The same
collection and graph construction on all of $X$ now gives its
ordinal type.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{p:full}
Over $B_i$, $\Delta_0$-Collection and \eqref{e:seg} together imply
$\Con(\Sd)$. In particular full one-way $\Pi_2$ reflection with
parameters implies $\Con(\Sd)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{l:collapse} and well-orderability every set has an
initial ordinal as cardinal. Each infinite cardinal $\eta$ has a
successor. To see this, form the set of well-orders on subsets of
$\eta$ with their fields, take the quotient by isomorphism, and
order the classes by proper initial segment. The quotient exists
by bounded Separation in the power set of the space of codes, using
the space of relations on $\eta$ to bound isomorphism tests.
Below each class the predecessors are enumerated in order by
a representative. For any nonempty set of classes, choose a member
and look at or below it to find a least member. The quotient
therefore has an ordinal type. Its elements realize exactly the
ordinals injectable into $\eta$, so its type is $\eta^+$.
The simultaneous choice of injections in Lemma~\ref{l:local}
proves regularity of this successor.

Put
\[
           \nu=2^\kappa,\qquad \tau=(2^\nu)^+,\qquad Q=|V_\tau|.
\]
With the hierarchy through $\tau$ and $\Pow(V_\tau\times Q)$ as
parameters, bounded Separation gives the sequence of cardinals
$|V_\alpha|$ for $\alpha<\tau$ by least injection bounds.
They increase strictly, so their supremum is at least $\tau$.
It equals $Q$ by choosing injections of the levels simultaneously
and bounding their tagged union. It follows that $\cf(Q)=\tau$,
and the next level above any injection target supplies the power
set estimate making $Q$ strong limit. The rank axiom gives $V_Q$.
Lemma~\ref{l:setshift} applies with $i=1$ since either local scheme
implies (L0). The reflection claim follows from Lemma~\ref{l:collection}.
\end{proof}

In the cut of Proposition~\ref{p:plus} one can now exhibit a
particular failure of Separation. In $\CC_i+(*)$ choose the witness $\gamma$
of \eqref{e:A} at zero and take $R$ to be two consecutive copies of
$\gamma$. If $D_R$ existed, the argument of Lemma~\ref{l:collapse}
for this particular order would give $\gamma+\gamma\downarrow$.
Thus this one trace is missing, even with strict prenex reflection.
Conversely, adding to $(*)$ the instances of reflection in
\eqref{e:disagree} for the single certificate predicate of
\eqref{e:seg} already gives the consistency bound above.

\Needspace{6\baselineskip}
\subsection{A set of indiscernibles}

Let $\mathsf E_2$ assert that some initial ordinal $q>\kappa$
satisfies $q\to(\omega)^{<\omega}_2$, with a \emph{set} giving
the increasing homogeneous sequence. Over $\Z$ with the designated
inaccessible this agrees with $\DD_2$. One direction uses Separation
on $\omega\times q$ and the other uses the set graph as a parameter.

\Needspace{5\baselineskip}
\begin{proposition}\label{p:strong}
Each $B_i+\mathsf E_2$ proves the existence of two strongly
inaccessible cardinals and proves $\Con(\Sd)$.
\end{proposition}

\begin{proof}
Fix a witness $q$. Expand $V_{q+20}$ by a well-order and names for
$q$ and every natural number. Here $q+20$ denotes twenty successors,
leaving room for the relations used below. Apply the length coding
of Lemma~\ref{l:bad} to the Skolemized structure, taking the
ordinals below $q$ as possible generators. By $\mathsf E_2$ we get
a set of indiscernibles of order type $\omega$. As in that lemma,
the forward shift induces an elementary embedding $k$ of their set
hull into itself. Some ordinal below $q$ is moved. The least moved
ordinal of the hull satisfies
\[
                        \epsilon<k(\epsilon)<k(q)=q .
\]
The cofinal map and power set arguments of Lemma~\ref{l:bad}
show that $\epsilon$ is strongly inaccessible in the hull.
All well-orders, segment comparisons and maps in that argument for
ordinals below $q$ have ranks below $q+20$. Elementarity of $k$
gives the same property for $k(\epsilon)$. Elementarity of the
hull in $V_{q+20}$ gives two such ordinals in that structure, and
the rank bound makes them strongly inaccessible in the ambient
universe.

Let $\rho<\sigma$ be two such cardinals. We verify $\Z+I$ uniformly
in the set structure $V_\sigma$. By Lemma~\ref{l:bounded} at
$\sigma$, each $a\in V_\sigma$ has size less than $\sigma$.
Given an internal formula code for a functional relation on $a$,
use the set satisfaction table of $V_\sigma$ to separate its graph
in $a\times V_\sigma$. Regularity bounds the ranks in its range by
an ordinal below $\sigma$, so the image is in $V_\sigma$.
The same table gives Separation. Rank closure gives the other axioms
and $\rho$ witnesses $I$. This structure has the ambient arithmetic.
By Theorem~\ref{k:chain}, $\Z+I$ proves $\Con(\KK_2)$ and
$\pa$ proves $\Con(\KK_2)\to\Con(\Sd)$. Apply the two fixed proofs
in $V_\sigma$ and use agreement on arithmetic to conclude
$\Con(\Sd)$ in the ambient theory.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}\label{c:degree}
Over $B_i+(*)$, either a strict $\Sigma_1$ or a strict $\Pi_1$
definition of the output graph in place of the definition in
$\DD_2$ gives a principle equivalent to $\mathsf E_2$.
\end{corollary}

\begin{proof}
For a strict $\Sigma_1$ graph, collect for each $n\in\omega$ the
output and its existential certificate by $\Delta_0$-Collection.
Bounded Separation then gives the graph. For a strict $\Pi_1$ test
$\forall u\,\psi_0(n,x,u,p)$, the correct value at $n$ is the unique
$x<q$ for which every other candidate has a counterexample.
Collecting counterexamples on $q\setminus\{x\}$ gives the equivalent
test
\[
      x<q\ \land\ \exists b\ \forall y\in q\
           (y=x\lor\exists u\in b\ \neg\psi_0(n,y,u,p)).
\]
This is strict $\Sigma_1$ after moving $\exists b$ to the front.
For variable codes include the accepting or rejecting bounded
truth certificates of Lemma~\ref{l:tables} in the collected data.
Conversely, a set graph is its own parameter for a bounded test.
\end{proof}

The additional Collection compatible with $\DD_2$ by
Proposition~\ref{p:plus} already suffices to turn a definition
one level lower into a set, by Corollary~\ref{c:degree}.
For either strengthening in
Propositions~\ref{p:full} and~\ref{p:strong}, the resulting theory,
if consistent, cannot have its consistency follow in $\pa$ from
$\Con(\FS_i)$. Otherwise the theory would prove its own consistency.
All these comparisons allow set parameters.

\Needspace{6\baselineskip}
\section{The theory of the small universe over ZFC}\label{sec:diagrams}

We return to the question about extensions of $\Z$. The ordinal
sum condition \eqref{e:A} is incompatible with $\Z$, and over
$\Z$ the partition sentence $\DD_2$ yields a set of indiscernibles.
In both cases we have been asking what can be done in the surrounding
universe. To obtain an extension of $\Z$ we now ask what the small
sets can say about that universe.

Fix $i$ and put $T=\PP_i(\kappa)$. Add a name $U$ for $V_\kappa$
by definition and include the theorem $\exists x\,(x\in U)$ as
a redundant axiom. Let $F$ range over standard finite fragments of
this presentation containing both added axioms. We code a fragment
by a finite list with the data identifying each axiom instance.
Let $\Phi$ range independently over standard finite lists of
membership formulas, including formulas with no free variables.

\Needspace{5\baselineskip}
\begin{definition}\label{d:diagram}
Let $\ZZ_i$ consist of $\Z$ and the following axiom for each $F,\Phi$.
For every set $a$ there are a set structure $\mathcal M\models F$
and an injection $e:a\to U_{\mathcal M}$ such that for each
$\varphi\in\Phi$ and every tuple $\vec x$ from $a$ of the appropriate
arity,
\begin{equation}\label{e:diagram}
       \varphi(\vec x)\quad\longleftrightarrow\quad
       (U_{\mathcal M}, E_{\mathcal M}\!\upharpoonright U_{\mathcal M})
                               \models\varphi(e\vec x).
\end{equation}
Here $E_{\mathcal M}$ is the membership relation of $\mathcal M$
and $U_{\mathcal M}$ is the extension of its interpretation of $U$.
\end{definition}

Each formula on the left is written out in the axiom. This gives
a recursive scheme without a truth predicate for the universe.
We include the codes of $F$ and $\Phi$ in the axiom annotation so
that the instance can be recovered directly.
For example, $x\in y$ in $\Phi$ makes the copy of $a$ an induced
membership substructure. Adding $\exists z\,(x\in z\land z\in y)$
asks for agreement even when a witness lies outside the copy.
There is no well-foundedness requirement on $\mathcal M$.

\Needspace{6\baselineskip}
\subsection{Realizing the diagram inside the small universe}

\Needspace{5\baselineskip}
\begin{lemma}\label{l:diagram}
For each $F,\Phi$, the theory $T$ proves the corresponding axiom
of Definition~\ref{d:diagram} relativized to $U$.
\end{lemma}

\begin{proof}
Fix $a\in U$. Inside $U$, give each $x\in a$ a new constant
$\dot x$. Enlarge $F$ by $\dot x\in U$ for all these constants,
inequalities between distinct ones and, for each $\varphi\in\Phi$
and tuple from $a$, the sentence
\[
 \begin{cases}
     \varphi^U(\dot{\vec x})&\text{if }\varphi(\vec x)
                                      \text{ holds in the actual }U,\\
     \neg\varphi^U(\dot{\vec x})&\text{otherwise}.
 \end{cases}
\]
Here $U$ in the constructed sentences is a symbol of the object
language. The test choosing the sign is the given formula evaluated
in the small universe. The resulting theory $\Gamma$ is a set in
$U$ by its $\Z$ axioms, since the list of tests is fixed and finite.

The intended interpretation of the constants makes every assumption
true in the ambient universe. To infer that $U$ sees no proof of a
contradiction, we must also deal with proofs of nonstandard length.
There is a fixed finite list of formula patterns for the assumptions.
Cut elimination will bound the logical depth of every formula
we have to evaluate, even when the height of the proof has no
standard bound.

More precisely, use a relational language with constants, replacing
equality if necessary by a binary relation with the finite equivalence
and congruence axioms for membership. A model can subsequently be
quotiented in $U$. If $U$ saw a contradiction, put the internally
finite list of assumptions used in the antecedent of a sequent with
empty succedent. Cut elimination in $U$ gives a cut-free derivation
of this sequent \cite[Ch.~4]{TS}. Constants can be treated as free
parameters. By the subformula property, every formula occurrence
in the derivation comes, up to substitution and renaming, from
a subformula of a pattern on the list
\[
  F,\qquad \dot x\in U,\qquad \dot x\ne\dot y,\qquad
  \pm\varphi^U(\dot{\vec x})\quad(\varphi\in\Phi),
  \qquad\text{the equality axioms}.
\]
Here $\pm$ means either sign. Only variables and constants are
substituted for variables. Let $d$ be the greatest logical depth
of the displayed patterns after expansion of abbreviations. It is
a fixed standard number depending only on $F,\Phi$. Substitution
preserves this bound, so $U$ proves that it applies throughout
the cut-free derivation.

For each fixed $j\le d$ write an ambient formula
$\operatorname{Tr}_j(e,s)$ for truth at depth at most $j$ under
assignment $s$. At depth zero read variables from $s$, interpret
$\dot x$ by $x$, give the distinguished constants their actual
values and use identity for equality. At the next depth retain
the atomic clause and apply the connective and quantifier clauses
to the preceding predicate. This finite construction gives
agreement of successive predicates on their common domain and
the substitution law for variables and constants. Both follow
by induction on the construction, with assignment update at the
quantifier step. Thus two occurrences of one formula receive the
same test even if they descend from different assumptions.

Using $\operatorname{Tr}_d$, express validity of a sequent by one
ambient formula quantifying over finite assignments to its free
variables. Each assignment is an individual graph. Pairing and
Union suffice to extend it at an eigenvariable, and a restriction
or update uses bounded Separation. The truth clauses and substitution
law give validity at the leaves and preservation at every inference.
By (L0) we have induction on proof height for this ambient formula,
and $U$ has the same natural numbers. The end sequent is therefore
valid. But all its assumptions hold under the intended interpretation
and its succedent is empty.

Thus $U$ regards $\Gamma$ as consistent. Apply completeness in $U$
for this set-sized language. The model obtained there and the
interpretations of the new constants give the required injection,
since the inequalities keep distinct names apart in the equality
quotient.
For each formula on the fixed list, induction on its formation
identifies satisfaction in the small part of the model with
satisfaction of its relativization.
\end{proof}

\Needspace{6\baselineskip}
\subsection{How much of the diagram is needed?}

\Needspace{5\baselineskip}
\begin{theorem}\label{t:Z}
For every sentence $\sigma$ of pure membership,
\[
    \ZZ_i\vdash\sigma
       \quad\Longleftrightarrow\quad
    \PP_i(\kappa)\vdash\sigma^{V_\kappa}
       \quad\Longleftrightarrow\quad
    \FS_i\vdash\sigma^{\V}.
\]
In particular $\ZZ_i\ec\FS_i$. The same conclusions hold if one
keeps only the instances with $a=\varnothing$ and $\Phi$ a single
sentence.
\end{theorem}

\begin{proof}
By Lemmas~\ref{l:local} and~\ref{l:diagram}, a proof in $\ZZ_i$
translates to a proof in $T$ relativized to $U$. Conversely,
a proof in $T$ of $\sigma^U$ uses a finite fragment $F$, enlarged
if necessary by the defining conditions for $U$. Take the instance
for $F$, $\Phi=\{\sigma\}$ and $a=\varnothing$. A sentence has the
empty tuple as its assignment. Soundness of the given proof in the
set model of $F$ yields $\sigma$ in its small part. Agreement in \eqref{e:diagram} on the
empty tuple gives $\sigma$ in the universe. This uses only the
stated restricted instances. The other equivalence is
Theorem~\ref{t:main}.

For the consistency assertion the first translation computes $d$
from each annotated instance, writes out the finite sequence of
partial truth formulas and generates their agreement and substitution
proofs and the induction instance of Lemma~\ref{l:diagram}.
Cut elimination and completeness enter as fixed theorems of the
small $\Z$. The proof transformation in $\pa$ need never perform
cut elimination on a putative contradiction in $\Gamma$.
The reverse translation extracts the
finite axiom list of the input proof and the corresponding
soundness derivation for set structures. As in
Lemma~\ref{l:conversion}, induction in $\pa$ verifies these
operations on proof codes. Apply them to a contradiction.
\end{proof}

The restriction to a scheme is essential. For any particular finite
fragment the small universe can verify the existence of the required
model. A single assertion quantifying over \emph{all} finite fragment
codes and demanding a model for each would imply $\Con(T)$, since
every proof uses only finitely many axioms. By Theorem~\ref{t:Z}
and Theorem~\ref{t:main}, $\pa$ proves $\Con(T)\leftrightarrow
\Con(\ZZ_i)$. Hence a consistent $\ZZ_i$ cannot prove that uniform
assertion.

\Needspace{6\baselineskip}
\section{Separation in the language of small sets}\label{sec:end}

The difference between the two trace principles survives the passage
to pure membership. In fact an arithmetic sentence distinguishes
the two resulting extensions of $\Z$.

\Needspace{5\baselineskip}
\begin{corollary}\label{c:smallseparation}
Every theorem of $\ZZ_0$ is a theorem of $\ZZ_1$, and
\[
                         \ZZ_1\vdash\Con(\ZZ_0).
\]
The inclusion of the two sets of theorems is proper if $\ZZ_0$
is consistent.
\end{corollary}

\begin{proof}
For inclusion apply Theorem~\ref{t:Z} to $\Ss\subseteq\Sd$.
Theorem~\ref{t:mainbounds} gives $\Con(\Ss)$ in the arithmetic
of the small sets of $\Sd$. By Theorem~\ref{t:Z} this is a theorem
of $\ZZ_1$. The same theorem gives a proof in $\pa$ of
$\Con(\Ss)\leftrightarrow\Con(\ZZ_0)$, which $\ZZ_1$ can use.
The last assertion follows from the second incompleteness theorem.
\end{proof}

The comparison leaves two choices of axioms to understand. The
first concerns the small universe itself. The second concerns the
ambient universe needed to interpret it.

\Needspace{5\baselineskip}
\begin{question}
Can the finite fragments in Definition~\ref{d:diagram} be replaced
by a reflection or cardinal principle over $\Z$ that makes no
reference to the surrounding comparison theories?
\end{question}

\Needspace{5\baselineskip}
\begin{question}
Can a partition or reflection principle $P$ from classical set
theory, formulated without coding definitions of sequences or
asserting the failure of ordinal sums, give
$\Base+P+\Rdef(\theta_i)\ec\FS_i$ for both $i$?
\end{question}

For the second question, Theorem~\ref{k:chain} and
Corollary~\ref{c:obstruction} place strict prenex reflection below
the required bounds.
Propositions~\ref{p:full} and~\ref{p:strong} place full one-way
$\Pi_2$ reflection and the set partition relation above them, with
the parameter conventions used here. The difference between the two
partition principles can be read directly in Lemma~\ref{l:term}.
Evaluating a term requires the type of one finite tuple. Constructing
the shift as a set by this method requires all these types together.

\Needspace{10\baselineskip}
\pdfbookmark[1]{References}{refs}

\end{document}